\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=25mm,headheight=15pt]{geometry}
\usepackage{fancyhdr,xcolor}
\usepackage{needspace}
\usepackage{xurl}
\usepackage[unicode,colorlinks=true,linkcolor=blue!45!black,
  citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}

\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheoremstyle{cnplain}{5pt}{5pt}{\normalfont}{}{\bfseries}{.}{0.6em}{}
\theoremstyle{cnplain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\renewcommand{\proofname}{Proof}
\makeatletter
\renewenvironment{proof}[1][\proofname]{\par
  \pushQED{\qed}\normalfont\topsep6\p@\@plus6\p@\relax
  \trivlist\item[\hskip\labelsep\bfseries #1\@addpunct{.}]\ignorespaces
}{\popQED\endtrivlist\@endpefalse}
\makeatother
\newcommand{\Pcal}{\mathcal P}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Sser}{\mathfrak S_2}
\hypersetup{pdftitle={On the distribution of twin practical numbers},pdfauthor={Zhoulin Cui}}
\title{On the distribution of twin practical numbers}
\author{Zhoulin Cui\\[3pt]
  {\normalsize\href{mailto:cuizl02@163.com}{\texttt{cuizl02@163.com}}}}
\date{}
\makeatletter
\renewcommand{\maketitle}{%
  \begin{center}
    {\LARGE\@title\par}\vspace{12pt}
    {\large\@author\par}\vspace{6pt}
  \end{center}%
  \thispagestyle{plain}}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
Let $T_2(x)$ count the integers $n\le x$ for which $n$ and $n+2$ are practical. We prove
\[
 T_2(x)=\mathfrak S_2\operatorname{Li}_2(x)-2\mathfrak D_2\operatorname{Li}_3(x)
       +o(x/\log^3x).
\]
We also obtain a second-order formula for practical multiples. The proof combines a decomposition into a practical prefix and a centered rough factor, a weighted determinant estimate, and a Ramanujan expansion of a finite divisor model. The method also yields a second-order mixed correlation with a squarefree condition.
\end{abstract}
\noindent\textbf{Keywords.} Practical numbers; twin practical numbers; Buchstab function; shifted correlations; Ramanujan sums; dispersion.

\section{Introduction}\label{sec1}
Srinivasan \cite{Srinivasan} introduced practical numbers in 1948: a positive integer $n$ is practical if every integer in $[1,n]$ is a sum of distinct positive divisors of $n$. Stewart \cite{Stewart} and Sierpi\'nski \cite{Sierpinski} subsequently characterized these integers by inequalities between successive prime factors. Let $\Pcal$ be their set and $\chi=\one_{\Pcal}$ its indicator.

In 1991, Margenstern \cite{Margenstern} proved that infinitely many pairs $n,n+2$ are practical and conjectured that their counting function satisfies
\[
 T_2(x):=\sum_{n\le x}\chi(n)\chi(n+2)
       \sim C\frac{x}{\log^2x}\qquad(C>0).
\]
His construction gives $T_2(x)\gg\log\log x$; see also the introduction of \cite{Melfi2002}. Melfi \cite{Melfi1996} obtained $T_2(x)\gg\log x$, and later proved \cite[Theorem~1.1]{Melfi2002} that, for every $k>2+\log(3/2)$ and sufficiently large $x$,
\[
 T_2(x)>x\exp(-k\sqrt{\log x}).
\]

The corresponding one-variable conjecture was settled by Weingartner \cite{W2015}, who proved that $\sum_{n\le x}\chi(n)\sim cx/\log x$ for a positive constant $c$. For pairs, Pomerance and Weingartner \cite[Theorem~3 and Corollary~3]{PW2022} established
\begin{equation}\label{eq1.1}
 \frac{x}{(\log x)^{9.5367}}<T_2(x)\ll\frac{x}{(\log x)^2}
\end{equation}
for sufficiently large $x$. These estimates do not yield the conjectured asymptotic.

We establish Margenstern's conjectured asymptotic and determine a second term. Write
\[
 \operatorname{Li}_j(x)=\int_2^x\frac{\dd t}{(\log t)^j}
 \qquad(j\ge1,\ x\ge2).
\]

\Needspace{14\baselineskip}
\begin{theorem}\label{thm1.1}
As $x\to\infty$,
\begin{equation}\label{eq1.2}
 T_2(x)=\Sser\operatorname{Li}_2(x)-2\mathfrak D_2\operatorname{Li}_3(x)
       +o(x/\log^3x),
\end{equation}
where $\Sser$ and $\mathfrak D_2$ are the absolutely convergent series in \eqref{eq2.8} and
\[
2\mathfrak D_2\ge\log(7/2)\Sser>0.
\]
Equivalently,
\[
 T_2(x)=\frac{\Sser x}{\log^2x}
       +2(\Sser-\mathfrak D_2)\frac{x}{\log^3x}+o(x/\log^3x).
\]
\end{theorem}

For $d\ge1$, let
\[
 P_d(x)=\sum_{\substack{n\le x\\d\mid n}}\chi(n),\quad  c_d=\lim_{x\to\infty}\frac{\log x}{x}P_d(x).
\]
Weingartner \cite[Corollary~3]{W2021} proved that the limit exists. Define
\begin{equation}\label{eq1.3}
 \begin{aligned}
 \ell_{p,j}=\log\frac{1-p^{-j-1}}{1-p^{-j}},\quad
  M_d=\sum_p\sum_{j\ge1}\ell_{p,j}c_{[d,p^j]},
 \end{aligned}
\end{equation}
where $p$ runs over primes and $[a,b]$ denotes the least common multiple.

\Needspace{7\baselineskip}
\begin{theorem}\label{thm1.2}
For each fixed integer $d\ge1$, the series defining $M_d$ is absolutely convergent and, as $x\to\infty$,
\begin{equation}\label{eq1.4}
 P_d(x)=c_d\operatorname{Li}_1(x)-M_d\operatorname{Li}_2(x)+o_d(x/\log^2x).
\end{equation}
\end{theorem}

\paragraph{The difficulty and the method.}
The distinction between one-variable counting and fixed-shift correlations is essential here. The practical-component decomposition of Weingartner \cite{WComponent2015} reduces the one-variable problem to counts of rough integers and hence to a Buchstab equation. For a pair of shifted integers, however, the two practical components are linked by an additive equation. Separate estimates of their densities do not determine the correlation. The local divisor densities specify a candidate main term, but the arithmetic fluctuations about these densities must still be controlled at a fixed shift. The upper-bound sieve in \cite{PW2022} is well suited to estimates for the order of magnitude, but does not by itself identify this main term, let alone its second-order correction.

The general problem of transferring arithmetic correlations to tractable local data has been approached through dispersion, combinatorial decompositions and Fourier methods. For multiplicative functions, Linnik-type identities and well-factorable weights are important tools; see, for example, the treatment of the Titchmarsh divisor problem by Drappeau and Topa\c{c}o\u{g}ullar\i{} \cite{DrappeauTopacogullari}. Finite Ramanujan expansions provide an exact language for local correlations of divisor sums \cite{CoppolaMurtySaha,CoppolaMurty}. More recently, weighted dilation graphs \cite{Dilation2026} and Walsh's work on shifted divisor functions \cite{Walsh2026} have offered a route from multiplicative structure to fixed-shift estimates. Lichtman's determinant approach to binary Chowla correlations \cite{Lichtman2026} supplies a different way of exploiting the presence of prime factors in well-separated intervals. Practical numbers are not described by a multiplicative function, so none of these approaches can be applied to their indicator without first taking account of the recursive inequalities in the Stewart--Sierpi\'nski criterion.

Our approach is to combine the determinant estimate with a finite Ramanujan expansion, using a prefix decomposition to connect the two. After the first complete practical prefix of a prescribed power size is fixed, the remaining practicality constraints reduce to two scalar comparisons. This gives a family of convolutions in which one factor is rough and both factors have power-scale lengths. A density for the rough factor is constructed by removing its largest prime factor. Subtracting this density produces character--Mellin cancellation, uniformly in the frequency ranges needed in the determinant argument. We extend the latter argument to separated weights on the selected primes, which permits the recursive practicality constraints at the other endpoint to be handled without assuming multiplicativity. The estimate needed for the twisted prime sums follows from the zero-free half-plane $\Re s>7/8$ established in \cite{QRH2026}.

This first transfer takes place before any divisor truncation of the density model. It is important that we do not approximate the original practical indicator in absolute mean by a short divisor sum. Rather, the centered fixed-shift correlation is estimated first, and only then is the roughness condition in the model expanded by a finite sieve. The second transfer uses the distribution theorem for unbalanced convolutions of Fouvry and Radziwi\l\l{} \cite{FR2022}. In particular, a short prime factor gives sufficient distribution in fixed reduced classes to evaluate the resulting divisor model. The Ramanujan identity \eqref{eq:unit-ramanujan} turns these progression estimates into a spectral correlation. Despite the length of the divisor expansion, only a logarithmic range of Ramanujan coefficients is needed to recover the main terms. This is the link between the arithmetic transference and the density calculation; the proof does not invoke the weighted dilation-graph comparison theorem.

The second-order calculation is also an essential part of the argument. Theorem~\ref{thm1.2} identifies the correction to the one-variable density through the mean of $\log(\sigma(n)/n)$ on practical multiples. The Buchstab equation yields this term, and the uniform bounds for the divisor means allow it to pass through the Ramanujan series. The resulting constants in Theorem~\ref{thm1.1} therefore incorporate the joint local conditions of the two endpoints, rather than an independence approximation based only on the global density of practical numbers.

Section~\ref{sec2} collects the counting and Fourier preliminaries. Section~\ref{sec3} proves the second-order formula for practical multiples, constructs continuous divisor densities directly from the largest prime factor, and evaluates their Ramanujan correlation. Section~\ref{sec3.3} develops the arithmetic transfer, and Section~\ref{sec3.6} completes the proof by dispersion. Section~\ref{sec:applications} treats mixed correlations and explains how the recursive criterion can be used for other arithmetic sets.

\section{Preliminaries}\label{sec2}
\subsection{Practical components and counting estimates}\label{sec2.1}
All logarithms are natural, and $\log_2 u=\log\log u$. We use $\one_E$ for an indicator and $(a,b)$ for the greatest common divisor. Subscripts in $O$ and $\ll$ indicate permitted dependence of the implicit constant.

Write $\sigma(a)=\sum_{d\mid a}d$ and $\theta(a)=\sigma(a)+1$. The Stewart--Sierpi\'nski criterion \cite{Stewart,Sierpinski} states that $n=p_1^{v_1}\cdots p_k^{v_k}$, with $p_1<\cdots<p_k$ and $v_i\ge1$, is practical if and only if
\begin{equation}\label{eq2.1}
 p_i\le\theta(p_1^{v_1}\cdots p_{i-1}^{v_{i-1}})\qquad(1\le i\le k).
\end{equation}
The empty product is $1$; in particular, $1$ is practical and every initial prime-power product of a practical number is practical. Also,
\begin{equation}\label{eq2.2}
 a\le\theta(a)\le a(2+\log a).
\end{equation}

Let $P^+(n)$ and $P^-(n)$ be the largest and smallest prime factors of $n$, with $P^+(1)=1$ and $P^-(1)=\infty$. We use \cite[Corollary~3]{W2021} and \cite[Lemma~1]{W2023} in the forms
\begin{equation}\label{eq2.3}
 P_d(t)=c_d\frac{t}{\log t}+O_d(t/\log^2t),\qquad
 P_d(t)\ll\frac{t\log(2d)}{d\log(2t)},
\end{equation}
the second estimate being uniform for $d,t\ge1$. For $X\ge d$ and $y\ge2$, we also have
\begin{equation}\label{eq2.4}
 \sum_{\substack{a\le X,\ d\mid a,\ a\in\Pcal\\P^+(a)\le y}}1
 \ll\frac{X\log(2d)}{d\log(2X/d)}e^{-\log(X/d)/(3\log y)}.
\end{equation}
To deduce \eqref{eq2.4} from \cite[Corollary~4]{PW2022}, let $\mathcal B_\psi$ be the set given by \eqref{eq2.1} with $\theta$ replaced by $\psi$, including $1$. Since
\[
 \theta(ab)\le\sigma(a)\sigma(b)+1\le b^2\theta(a),
\]
the criterion gives, for every $p\mid m$,
\[
 dm\in\Pcal\ \Longrightarrow\ p\le\theta(dm_{<p})\le d^2\theta(m_{<p}),
 \qquad m_{<p}=\prod_{r<p}r^{v_r(m)}.
\]
Thus $dm\in\Pcal$ implies $m\in\mathcal B_{d^2\theta}$. Consequently,
\[
 \begin{aligned}
 \sum_{\substack{a\le X,\ d\mid a,\ a\in\Pcal\\P^+(a)\le y}}1
 &\le \sum_{\substack{m\le X/d,\ m\in\mathcal B_{d^2\theta}\\P^+(m)\le y}}1\\
 &\ll \frac{X\log(2d)}{d\log(2X/d)}
 e^{-\log(X/d)/(3\log y)},
 \end{aligned}
\]
by the cited corollary with $\alpha=0$ and $z=d^2$, using $\theta(n)\ll n\log\log(3n)$.

The practical-component decomposition \cite[Lemma~1 and Theorem~1]{WComponent2015} is
\[
 n=g(n)b,\qquad g(n)\in\Pcal,\qquad P^-(b)>\theta(g(n)),
\]
where $g(n)$ is the largest practical divisor of $n$. Put $V(t)=\prod_{p\le t}(1-1/p)$. By \cite[Corollary~1]{WComponent2015}, the density of $g(n)=a$ is $\alpha_a=V(\theta(a))/a$, and
\begin{equation}\label{eq2.5}
 \sum_{a\in\Pcal}\alpha_a=1.
\end{equation}
For $d'=d/(a,d)$, the Chinese remainder theorem (CRT) gives the density of $g(n)=a$, $d\mid n$ as
\[
 \delta_d(a)=\frac{V(\theta(a))}{ad'}\one_{P^-(d')>\theta(a)},\qquad
 \sum_{a\in\Pcal}\delta_d(a)=1/d.
\]
Indeed, for every $Y\ge1$,
\[
 0\le\frac1d-\sum_{\substack{a\le Y\\a\in\Pcal}}\delta_d(a)
 \le 1-\sum_{\substack{a\le Y\\a\in\Pcal}}\alpha_a
 \longrightarrow0\qquad(Y\to\infty),
\]
by \eqref{eq2.5}.

\subsection{A small-prime sieve}\label{sec2.2}
\begin{lemma}\label{lem2.1}
Fix $0<\vartheta<1$ and $N>0$. Let $2\le y\le\exp((\log x)^\vartheta)$, and exclude $\nu(p)\le2$ classes modulo each prime $p\le y$. If $S(I)$ counts the remaining integers in an interval $I$, then, uniformly in the excluded classes,
\begin{equation}\label{eq2.6}
 S(I)=|I|\prod_{p\le y}(1-\nu(p)/p)(1+O_N((\log x)^{-N}))+O_N(x^{o(1)}).
\end{equation}
Here $x^{o(1)}=\exp(O_{N,\vartheta}((\log x)^\vartheta\log_2 x))$.
\end{lemma}
\begin{proof}
Put $J=\lceil C_N\log_2 x\rceil$ and $V_*=\prod_{p\le y}(1-\nu(p)/p)$. Bonferroni's inequalities and CRT give
\[
 |S(I)-|I|V_*|\ll |I|\frac{(\sum_{p\le y}\nu(p)/p)^J}{J!}+(1+2y)^{J+1}.
\]
If $V_*=0$ the count is zero; otherwise $V_*\gg(\log(2y))^{-2}$. Since $\sum_{p\le y}\nu(p)/p\ll\log_2 x$, Stirling's bound proves \eqref{eq2.6} for sufficiently large $C_N$.
\end{proof}

We shall also use the smooth-divisor estimate of Lichtman \cite[Lemma~3.1]{Lichtman2026}: uniformly for $y\ge 3$ and $T\ge1$,
\begin{equation}\label{eq:smooth-tail}
 \sum_{\substack{a>T\\P^+(a)\le y}}\frac1a
 \ll \log(2y)\exp\left(-\frac{\log T}{\log y}\right).
\end{equation}
In particular, if $a_y(n)=\prod_{p\le y}p^{v_p(n)}$, then
\[
 \#\{n\le X:a_y(n)>T\}\le X\sum_{\substack{a>T\\P^+(a)\le y}}a^{-1}.
\]
Throughout the density and transfer arguments, we take $L=\log x$ and
\begin{equation}\label{eq3.11}
 z=\exp(L^{11/25}),\qquad Z=\exp(L^{3/5}).
\end{equation}
The active prime intervals in the determinant argument lie strictly below $z$.

\subsection{Divisor means and Ramanujan coefficients}\label{sec2.3}
For integers $q\ge1$ and $h$, put $e(t)=e^{2\pi it}$ and
\[
 R_q(h)=\sum_{\substack{a\bmod q\\(a,q)=1}}e(ah/q)
       =\sum_{d\mid(q,h)}d\mu(q/d),
\]
where $\mu$ is the M\"obius function. We write $\varphi$ for Euler's totient function.
Let $Q\ge1$ be an integer. For real functions $F,G$ modulo $Q$ depending only on $(n,Q)$, put
\[
 \operatorname{av}_Q H=\frac1Q\sum_{n=0}^{Q-1}H(n),\qquad
 C_d(F)=\operatorname{av}_Q\bigl(F(n)\one_{d\mid n}\bigr)\quad(d\mid Q).
\]
For $(r,q)=1$ and $q\mid Q$, multiplication by units modulo $Q$ gives
\[
 \operatorname{av}_Q\bigl(F(n)e(-rn/q)\bigr)
 =\frac1{\varphi(q)}\operatorname{av}_Q\bigl(F(n)R_q(n)\bigr).
\]
Denote this coefficient by $\widehat F_q$. Finite Fourier inversion and orthogonality give
\[
 F(n)=\sum_{q\mid Q}\widehat F_q R_q(n),\qquad
 \operatorname{av}_Q R_q(n)R_s(n+h)=\one_{q=s}R_q(h).
\]
Expanding $R_q$ in the coefficient formula, we obtain
\begin{equation}\label{eq2.7}
 \widehat F_q=\frac{1}{\varphi(q)}\sum_{d\mid q}d\mu(q/d)C_d(F),\qquad
 \operatorname{av}_Q F(n)G(n+h)=\sum_{q\mid Q}R_q(h)\widehat F_q\widehat G_q.
\end{equation}

The divisor densities $c_d,M_d$ in \eqref{eq1.3} give the coefficients
\begin{equation}\label{eq2.8}
 \begin{aligned}
 b(q)&=\frac{1}{\varphi(q)}\sum_{d\mid q}d\mu(q/d)c_d,\qquad
 m(q)=\frac{1}{\varphi(q)}\sum_{d\mid q}d\mu(q/d)M_d,\\
 \Sser&=\sum_{q\ge1}R_q(2)b(q)^2,\qquad
 \mathfrak D_2=\sum_{q\ge1}R_q(2)b(q)m(q).
 \end{aligned}
\end{equation}
Their absolute convergence follows from Lemma~\ref{lem3.1} below.
For the even-variable formulation $f(n)=\chi(2n)$, we use the coefficients
\begin{equation}\label{eq:compressed-constants}
 b_*(q)=\frac{2}{\varphi(q)}\sum_{d\mid q}d\mu(q/d)c_{2d},\qquad
 m_*(q)=\frac{2}{\varphi(q)}\sum_{d\mid q}d\mu(q/d)M_{2d}.
\end{equation}

\section{Practical multiples and their densities}\label{sec3}
\subsection{The second-order formula}
For a practical integer $a$, the ratio $\theta(a)/a$ supplies the second coefficient. We first record its mean and a uniform moment bound.

\begin{lemma}\label{lem3.1}
Let $r(a)=\log(\theta(a)/a)$. For fixed $d$,
\begin{equation}\label{eq3.1}
 \sum_{\substack{a\le X,\ d\mid a}}\chi(a)r(a)
 =(M_d+o_d(1))\frac{X}{\log X}.
\end{equation}
Uniformly for $X\ge2$ and $d\ge1$,
\begin{equation}\label{eq3.2}
 \sum_{\substack{a\le X,\ d\mid a}}\chi(a)(1+r(a))^2
 \ll \frac{\log^2(2d)}d\frac{X}{\log(2X)}.
\end{equation}
All the series in \eqref{eq1.3} and \eqref{eq2.8} are absolutely convergent.
\end{lemma}
\begin{proof}
The divisor-sum product gives
\[
 \begin{aligned}
 r(a)&=\log\frac{\sigma(a)}a+O(a^{-1})
 =\sum_{p^\nu\parallel a}\log\frac{1-p^{-\nu-1}}{1-p^{-1}}+O(a^{-1})\\
 &=\sum_{p^\nu\parallel a}\sum_{j=1}^{\nu}\ell_{p,j}+O(a^{-1})
 =\sum_p\sum_{j\ge1}\ell_{p,j}\one_{p^j\mid a}+O(a^{-1}),
 \end{aligned}
\]
where $0<\ell_{p,j}\ll p^{-j}$.
By \eqref{eq2.3},
\[
 \frac{\log X}{X}\sum_{\substack{a\le X\\d\mid a}}\chi(a)\one_{p^j\mid a}
 \ll\frac{\log(2[d,p^j])}{[d,p^j]},\qquad
 \sum_p\sum_{j\ge1}\frac{p^{-j}\log(2[d,p^j])}{[d,p^j]}<\infty,
\]
since $p^j\le[d,p^j]\le dp^j$. Also, $X^{-1}\log X\sum_{a\le X}a^{-1}\ll X^{-1}\log^2 X=o(1)$. Dominated convergence therefore gives \eqref{eq3.1}. Since $(1+r(a))^2\ll\sigma(a)/a=\sum_{e\mid a}1/e$, \eqref{eq2.3} gives
\[
 \sum_{\substack{a\le X\\d\mid a}}\chi(a)(1+r(a))^2
 \ll\frac{X}{\log(2X)}\sum_{e\ge1}\frac{\log(2[d,e])}{e[d,e]}.
\]
Writing $e=gm$ with $g=(d,e)$, we have
\[
 \begin{aligned}
 \sum_{e\ge1}\frac{\log(2[d,e])}{e[d,e]}
 &=\frac1d\sum_{g\mid d}\frac1g
   \sum_{\substack{m\ge1\\(m,d/g)=1}}\frac{\log(2dm)}{m^2}\\
 &\ll\frac{\log(2d)}d\sum_{g\mid d}\frac1g
 \ll\frac{\log^2(2d)}d.
 \end{aligned}
\]
This proves \eqref{eq3.2}. Writing $\tau(q)$ for the number of positive divisors of $q$, we obtain
\begin{equation}\label{eq3.3}
 M_d\ll\frac{\log^2(2d)}d,\quad
 |m(q)|\ll\frac{\tau(q)\log^2(2q)}{\varphi(q)},\quad
 |b(q)|\ll\frac{\tau(q)\log(2q)}{\varphi(q)}.
\end{equation}
The convergence follows from $|R_q(2)|\le2$ and $\tau(q),q/\varphi(q)\ll_\epsilon q^\epsilon$.
\end{proof}

\paragraph{The counting equation.}
Let $L=\log x$, $F_d(L)=e^{-L}P_d(e^L)$, and $w_a=\log\theta(a)=\log a+r(a)$. Let $\gamma$ be Euler's constant. The Buchstab function is defined by
\[
 \omega(u)=0\quad(u<1),\qquad
 \omega(u)=1/u\quad(1\le u\le2),\qquad
 (u\omega(u))'=\omega(u-1)\quad(u>2).
\]
Set
\[
 K(u)=e^{-\gamma}-\omega(u-1),\qquad
 \mathcal K_d(t)=\sum_{\substack{a\in\Pcal\\d\mid a}}\frac{K((t+r(a))/w_a)}{aw_a}.
\]
The term $a=1$ is well-defined. Both $K$ and its piecewise derivative decrease rapidly at infinity \cite[Lemma~1]{W2015}; the sole jump of $K$ is $-1$ at $2$.

We first obtain, uniformly for $d\le e^{L^{1/3}}$ and every fixed $N>0$,
\begin{equation}\label{eq3.4}
 F_d(L)=\int_0^{L/4}e^{-s}\mathcal K_d(L-s)\dd s+O_N(d^{-1}L^{-N}).
\end{equation}
Indeed, let $I=(x^{3/4},x]$, $X_0=e^{\sqrt L}$ and $N_d(a)=\#\{b>1:ab\in I,\ d\mid ab,\ P^-(b)>\theta(a)\}$. The component decomposition gives
\[
 P_d(x)-P_d(x^{3/4})=\sum_{a\in\Pcal}(|I|\delta_d(a)-N_d(a))+O(1).
\]
For $a\le X_0$, apply Lemma~\ref{lem2.1} to $b=d'v$, $d'=d/(a,d)$, if $P^-(d')>\theta(a)$; otherwise both $N_d(a)$ and $\delta_d(a)$ vanish. Since $\theta(a)\le a(2+\log a)$, the sieve applies with any fixed exponent in $(1/2,1)$. Including the omission of $b=1$, it gives
\[
 \begin{aligned}
 N_d(a)&=|I|\delta_d(a)(1+O_N(L^{-N}))+O_N(x^{o(1)}),\\
 \sum_{\substack{a\le X_0\\a\in\Pcal}}\bigl||I|\delta_d(a)-N_d(a)\bigr|
 &\ll_N xL^{-N}\sum_a\delta_d(a)+X_0x^{o(1)}
 \ll_N x/(dL^N).
 \end{aligned}
\]
For $a>X_0$, $d<\theta(a)$, so $d\mid ab$ is equivalent to $d\mid a$. Fan's integral form of de Bruijn's estimate \cite[Corollary~1.2]{Fan2024} is
\[
 \#\{1<b\le t:P^-(b)>y\}=\frac1{\log y}\int_1^t\omega(\log v/\log y)\dd v+O(te^{-c_1\sqrt{\log y}}),
\]
for $t\ge1$, $y\ge2$ (both sides' main terms vanish for $t<y$). For $a>x$, the actual count and the integral over $I/a$ both vanish. Differencing at the endpoints of $I/a$ for $a\le x$, the summed prime-sieve error is
\[
 x\sum_{\substack{X_0<a\le x\\d\mid a}}\frac{e^{-c_1\sqrt{\log\theta(a)}}}{a}
 \ll\frac{xL}d e^{-c_1 L^{1/4}}\ll_N\frac{x}{dL^N}.
\]
Using Mertens' formula, we obtain
\[
 \sum_{a>X_0}(|I|\delta_d(a)-N_d(a))
 =\int_I\sum_{\substack{a>X_0,\ a\in\Pcal\\d\mid a}}\frac{K((\log u+r(a))/w_a)}{aw_a}\dd u+O_N(x/(dL^N)).
\]
The Mertens error, including the infinite tail, is
\[
 \ll_N x\sum_{\substack{a>X_0\\d\mid a}}\frac{1}{a(\log a)^{2N+3}}
 \ll_N\frac{x}{d(\log X_0)^{2N+2}}\ll_N\frac{x}{dL^{N+1}}.
\]
The omitted kernel terms $a\le X_0$ satisfy $O_N(x/(dL^N))$ after integration by rapid decay. Now $P_d(x^{3/4})\le x^{3/4}/d$ and $u=e^{L-s}$ give \eqref{eq3.4}.

\paragraph{The kernel expansion.}
Put $H_d^0=\log^2(2d)/d$ and let $\mathbb M_d=\sum_{a\in\Pcal,\ d\mid a,\ \log a\ge1}a^{-1}\delta_{(\log a,r(a))}$, where $\delta_{(v,r)}$ denotes unit point mass at $(v,r)$; let $\mu_d$ be its first marginal. By rapid decay the terms $\log a<1$ are negligible in $\mathcal K_d$. By \eqref{eq3.2}, for $j\ge1$,
\[
 \int_{j<v\le j+1}(1+r)^2\dd\mathbb M_d
 \le e^{-j}\sum_{\substack{a\le e^{j+1},\ d\mid a}}\chi(a)(1+r(a))^2\ll H_d^0/j.
\]
Covering $I$ by unit intervals gives
\begin{equation}\label{eq3.5}
 \int_{v\in I}(1+r)^2\dd\mathbb M_d(v,r)\ll H_d^0(|I|+1)/V\qquad(I\subset[V,2V],\ V\ge1).
\end{equation}
For fixed $d$ there is a finite positive measure $\nu_d$ on $[0,\infty)$ such that
\[
 \frac{\log X}{X}\sum_{a\le X,\ d\mid a}\chi(a)\delta_{r(a)}\longrightarrow\nu_d,
 \qquad \nu_d(\mathbb R)=c_d,\quad \int r\dd\nu_d=M_d.
\]
To see this, let $\mathcal U,\mathcal V$ be finite sets of prime powers, and write $d_{\mathcal W}=[d,\operatorname{lcm}(\mathcal W)]$, with $\operatorname{lcm}(\varnothing)=1$. By inclusion-exclusion and \eqref{eq2.3},
\[
 \begin{aligned}
 &\frac{\log X}{X}\sum_{\substack{a\le X\\d\mid a}}\chi(a)
 \prod_{h\in\mathcal U}\one_{h\mid a}\prod_{h\in\mathcal V}(1-\one_{h\mid a})\\
 &\quad=\frac{\log X}{X}\sum_{\mathcal W\subseteq\mathcal V}(-1)^{|\mathcal W|}
 P_{d_{\mathcal U\cup\mathcal W}}(X)
 \longrightarrow\sum_{\mathcal W\subseteq\mathcal V}(-1)^{|\mathcal W|}c_{d_{\mathcal U\cup\mathcal W}}.
 \end{aligned}
\]
Thus $r_Y(a)=\sum_{p^j\le Y}\ell_{p,j}\one_{p^j\mid a}$ has a limiting distribution for each fixed $Y$. By Lemma~\ref{lem3.1},
\[
 \limsup_{X\to\infty}\frac{\log X}{X}\sum_{\substack{a\le X\\d\mid a}}\chi(a)|r(a)-r_Y(a)|
 \ll\sum_{p^j>Y}\frac{p^{-j}\log(2[d,p^j])}{[d,p^j]}\longrightarrow0.
\]
The measures are tight by \eqref{eq3.2}. Testing bounded Lipschitz functions and letting $Y\to\infty$ therefore gives the claimed weak limit. The first moments are uniformly integrable, since
\[
 \frac{\log X}{X}\sum_{\substack{a\le X,\ d\mid a\\r(a)>R}}\chi(a)r(a)
 \le\frac{\log X}{RX}\sum_{\substack{a\le X\\d\mid a}}\chi(a)r(a)^2\ll H_d^0/R.
\]
The mass and first moment of $\nu_d$ are consequently $c_d$ and $M_d$, by \eqref{eq2.3} and \eqref{eq3.1}. For bounded continuous $g$, put $A_g(t)=\sum_{a\le e^t,\ d\mid a}\chi(a)g(r(a))$. The weak limit gives $e^{-t}A_g(t)=(\int g\dd\nu_d+o_{d,g}(1))/t$. 
For $t_i=V+s_i$ with fixed $s_1<s_2$, partial summation yields
\[
 V\int_{t_1<v\le t_2}g(r)\dd\mathbb M_d
 =V[e^{-t}A_g(t)]_{t_1}^{t_2}+V\int_{t_1}^{t_2}e^{-t}A_g(t)\dd t
 \longrightarrow(s_2-s_1)\int g\dd\nu_d.
\]
These tests and \eqref{eq3.5} give the local weak convergence in $(s,r)$,
\begin{equation}\label{eq3.6}
 V\dd\mathbb M_d(V+s,r)\longrightarrow\dd s\,\nu_d(\dd r).
\end{equation}
The bound \eqref{eq3.5} controls the normalized first-moment tail on each unit interval by $O(H_d^0/R)$ for $r>R$. Thus the limit also gives $\int_{j<v\le j+1}r\dd\mathbb M_d=(M_d+o_d(1))/j$.

For $V>0$, $0\le\delta\le V/4$ and $0\le k\le1$ set
\[
 J_d(V;\delta,k)=\int_{v>V-\delta-kr}\frac{\dd\mathbb M_d(v,r)}{v+r},\qquad
 I_d(V)=\int_{\max(1,V)}^\infty F_d(v)\frac{\dd v}{v}.
\]
We claim, as $V\to\infty$ for fixed $d,\delta,k$,
\begin{equation}\label{eq3.7}
 J_d(V;\delta,k)-I_d(V)
 =\frac{c_d(\delta-1/2)+M_d(k-1/2)}{V^2}+o_{d,\delta,k}(V^{-2}),
\end{equation}
with uniform bound $O(H_d^0(1+\delta)/V^2)$ for the left side in the indicated ranges.
Indeed, for $V\ge1$ use $\dd\mu_d(v)=\dd F_d(v)+F_d(v)\dd v$ and $F_d(v)=c_d/v+o_d(v^{-1})$. The three corrections are
\begin{align*}
 \int_{(V,\infty)}\frac{\dd F_d(v)}v
 &=-\frac{F_d(V)}V+\int_V^\infty\frac{F_d(v)}{v^2}\dd v
 =-\frac{c_d}{2V^2}+o_d(V^{-2}),\\
 \int_{v>V}\left(\frac1{v+r}-\frac1v\right)\dd\mathbb M_d
 &=-\int_{v>V}\frac{r}{v^2}\dd\mathbb M_d+O(H_d^0/V^3)
 =-\frac{M_d}{2V^2}+o_d(V^{-2}),\\
 \int_{V-\delta-kr<v\le V}\frac{\dd\mathbb M_d}{v+r}
 &=\frac{\delta c_d+kM_d}{V^2}+o_{d,\delta,k}(V^{-2}).
\end{align*}
The second line uses $r^2/[v^2(v+r)]\le r^2/v^3$ for the remainder and sums the unit-interval first moments, since $\sum_{j\ge V}j^{-3}\sim(2V^2)^{-1}$; the possibly incomplete first interval contributes $O(H_d^0/V^3)$. For the last line, choose a continuity point $R$ of $\nu_d$ and put $s=v-V$. The boundary has zero $\dd s\,\nu_d(\dd r)$ measure, so \eqref{eq3.6} gives
\[
 \begin{aligned}
 V^2\int_{\substack{V-\delta-kr<v\le V\\r\le R}}\frac{\dd\mathbb M_d(v,r)}{v+r}
 &=\int_{\substack{-\delta-kr<s\le0\\r\le R}}\frac{V}{V+s+r}\,V\dd\mathbb M_d(V+s,r)\\
 &\longrightarrow\int_{[0,R]}(\delta+kr)\dd\nu_d(r).
 \end{aligned}
\]
As $r\ll\log(2+v)$, the moving region has $v\asymp V$ for large $V$ and $\delta\le V/4$. By \eqref{eq3.5} its tail, multiplied by $V^2$, is
\[
 \ll H_d^0\sum_{j\ge0}\frac{\delta+2^jR+1}{(2^jR)^2}\ll H_d^0((\delta+1)/R^2+1/R).
\]
This proves the limit and (with $R=1$, bounding $r\le1$ by \eqref{eq3.5}) the uniform bound. The first two corrections are $O(H_d^0/V^2)$ by \eqref{eq2.3}, \eqref{eq3.5}; bounded $V>0$ follows from $|J_d|+|I_d|\ll H_d^0$.

Let $\dd\lambda=-\dd K$ be the finite signed Stieltjes measure on $[2,\infty)$, including its unit atom at $2$. Rapid decay gives
\[
 K(t)=\lambda((t,\infty)),\qquad
 \int u^j|\dd\lambda(u)|<\infty\quad(j\ge0).
\]
For $s>0$, put $W(s)=\int_1^\infty e^{-su}\omega(u)\dd u$. Integrating the Buchstab equation and using $\omega(1)=1$, we obtain
\[
 -sW'(s)=e^{-s}(1+W(s)),\qquad
 \log(1+W(s))=E_1(s):=\int_s^\infty\frac{e^{-t}}t\dd t,
\]
where the second identity uses $W(s)\to0$ as $s\to\infty$. The Laplace transform $\mathcal L K(s)=\int_0^\infty e^{-su}K(u)\dd u$ therefore satisfies
\[
 \mathcal L K(s)=e^{-\gamma}/s-e^{-s}(e^{E_1(s)}-1),\qquad E_1(s)=-\gamma-\log s+s-s^2/4+O(s^3).
\]
In particular,
\[
 \mathcal L K(s)=\frac{e^{-\gamma}}s\bigl(1-e^{-s^2/4+O(s^3)}\bigr)+e^{-s}
 =1-(1-e^{-\gamma}/4)s+O(s^2).
\]
Consequently,
\begin{equation}\label{eq3.8}
 \int u\dd\lambda=\int_0^\infty K(u)\dd u=1,\qquad
 \int \frac{u^2}{2}\dd\lambda=\int_0^\infty uK(u)\dd u=1-e^{-\gamma}/4.
\end{equation}
Fubini's theorem (the absolute integrals are bounded by $O(H_d^0\int|\dd\lambda|)$) gives, for $0\le s\le L/4$,
\begin{align*}
 \mathcal K_d(L-s)&=\int J_d(L/u;s/u,1-1/u)\dd\lambda(u)+O_N(d^{-1}L^{-N}),\\
 B_d(L)&:=\int_1^\infty F_d(v)K(L/v)\frac{\dd v}{v}=\int I_d(L/u)\dd\lambda(u).
\end{align*}
The uniform bound in \eqref{eq3.7} is $O(H_d^0(u^2+su)/L^2)$ under this substitution. Thus \eqref{eq3.4}, \eqref{eq3.7} and dominated convergence against $e^{-s}\dd s\,|\dd\lambda(u)|$ yield
\begin{align*}
 \lim_{L\to\infty}L^2(F_d(L)-B_d(L))
 &=\int_0^\infty e^{-s}\int\left[c_d(su-u^2/2)+M_d(u^2/2-u)\right]\dd\lambda(u)\dd s\\
 &=e^{-\gamma}(c_d-M_d)/4,
\end{align*}
using \eqref{eq3.8} and $\int_0^\infty se^{-s}\dd s=1$. The omitted factor $e^{-L/4}B_d(L)$ is negligible. In particular,
\begin{equation}\label{eq3.9}
 F_d(L)=B_d(L)+\mathcal E_d(L),\qquad
 \mathcal E_d(L)=\frac{e^{-\gamma}(c_d-M_d)}{4L^2}+o_d(L^{-2}).
\end{equation}
Uniformly for $d\le e^{L^{1/3}}$ the error is $O(H_d^0/L^2)$ by the same bound. For larger $d$, \eqref{eq2.3} gives $|F_d(L)|\ll\log(2d)/(dL)$ and
\[
 |B_d(L)|\ll \frac{\log(2d)}d\int_1^\infty |K(L/v)|\frac{\dd v}{v^2}
 =\frac{\log(2d)}{dL}\int_0^L|K(u)|\dd u
 \ll\frac{\log(2d)}{dL}.
\]
Since $L<\log^3 d$ in this case, $\mathcal E_d(L)\ll H_d/L^2$ for $H_d=\log^5(2d)/d$, all $d$ and $L\ge1$.

\begin{proof}[Proof of Theorem~\ref{thm1.2}]
Put $h_d(L)=F_d(L)-(c_d-M_d)/L^2$. By \eqref{eq3.8}--\eqref{eq3.9},
\[
 h_d(L)=\int_1^\infty h_d(v)K(L/v)\frac{\dd v}v+e_d(L),\qquad e_d(L)\ll H_d/L^2,\quad e_d(L)=o_d(L^{-2}),
\]
where the last little-oh follows from the cancellation $e^{-\gamma}(c_d-M_d)/4-(c_d-M_d)(1-\int uK)=0$ and rapid decay of the tail $u>L$. Put $F(s)=h_d(e^s)$, $E_d(s)=e_d(e^s)$, $\Omega(s)=\omega(e^s-1)$ on $s\ge0$. Then
\[
 F(s)=\mathcal A-(F*\Omega)(s)+E_d(s),\qquad \mathcal A=e^{-\gamma}\int_1^\infty h_d(v)\dd v/v\ll H_d.
\]
Here $*$ is convolution on $[0,\infty)$. Let $Q$ solve $Q=1-Q*\Omega$ on $[0,\infty)$. The resolvent estimates in \cite[(4), (5), and the derivative estimate following (10)]{W2015} give
\[
 Q(0)=1,\qquad Q(s)=C_0e^{-s}+O(e^{-3s}),\qquad
 Q'(s)=-C_0e^{-s}+O(e^{-3s})\quad\text{a.e.},
\]
where $C_0=(1-e^{-\gamma})^{-1}$. Differentiating $Q+Q*\Omega=1$ gives $Q'+\Omega+Q'*\Omega=0$ almost everywhere. Hence
\[
 (I+\Omega*)\bigl(\mathcal A Q+E_d+Q'*E_d\bigr)
 =\mathcal A+E_d,
\]
and uniqueness of the Volterra equation yields $F=\mathcal A Q+E_d+Q'*E_d$.
Writing $R(s)=Q'(s)+C_0e^{-s}=O(e^{-3s})$, we have
\begin{align*}
 F(s)&=\mathcal A Q(s)+E_d(s)-C_0e^{-s}\int_0^s e^tE_d(t)\dd t
             +(R*E_d)(s),\\
 e^{-s}\int_s^\infty e^t E_d(t)\dd t&=o_d(e^{-2s}),\\
 e^{2s}|(R*E_d)(s)|&\ll\int_0^s e^{-u}|e^{2(s-u)}E_d(s-u)|\dd u=o_d(1).
\end{align*}
The last limit follows by dominated convergence, with majorant $O(H_de^{-u})$; the tail is also $O(H_de^{-2s})$. Therefore
\[
 F(s)=C_0e^{-s}\left(\mathcal A-\int_0^\infty e^tE_d(t)\dd t\right)+o_d(e^{-2s}),
\]
with uniform error $O(H_de^{-2s})$. Formula~\eqref{eq2.3} identifies the first coefficient as $c_d$. Consequently,
\[
 F_d(L)=\frac{c_d}{L}+\frac{c_d-M_d}{L^2}+o_d(L^{-2}),\qquad F_d(L)=\frac{c_d}{L}+O(H_d/L^2).
\]
Since
\[
 \operatorname{Li}_1(x)=\frac{x}{\log x}+\frac{x}{\log^2x}
      +O(x/\log^3x),\qquad
 \operatorname{Li}_2(x)=\frac{x}{\log^2x}+O(x/\log^3x),
\]
we obtain \eqref{eq1.4} and the uniform estimate ($d\ge1$, $x\ge3$)
\begin{equation}\label{eq3.10}
 P_d(x)=c_d\operatorname{Li}_1(x)+O(H_dx/\log^2x).
\end{equation}
\end{proof}

\subsection{Continuous divisor densities}\label{sec3.2}
For $u>0$ define directly
\begin{equation}\label{eq3.15}
 B_{x,d}(u)=\sum_{\substack{a\in\Pcal,\ d\mid a\\
 \max(Z,P^+(a))<u/a\le\theta(a)}}\frac{1}{a\log(u/a)}.
\end{equation}
This is the density obtained by replacing the largest prime factor of a practical multiple by a continuous variable. No common period or joint small-prime record is needed. Write $\Var_I$ and $\|\cdot\|_{\infty,I}$ for variation and supremum norm on $I$.

\begin{lemma}\label{lem3.3}
Fix $0<c<C$. Uniformly in $d\ge1$,
\begin{equation}\label{eq3.16}
 \|B_{x,d}\|_{\infty,[cx,Cx]}+\Var_{[cx,Cx]}(B_{x,d})
 \ll_{c,C}\frac{\log^2(2d)}{d\log x}.
\end{equation}
For every fixed $N>0$, uniformly for $d\le e^{(\log x)^{1/3}}$ and half-open intervals $I\subset[cx,Cx]$,
\begin{equation}\label{eq3.17}
 \int_I B_{x,d}(u)\dd u=\sum_{n\in I}\chi(n)\one_{d\mid n}
 +O_{N,c,C}(x/(d(\log x)^N)).
\end{equation}
\end{lemma}
\begin{proof}
Each summand in \eqref{eq3.15} is supported on an interval and, by \eqref{eq2.2}, can occur on $[cx,Cx]$ only for $x^{1/3}\le a\le Cx$ when $x$ is large. Its supremum plus variation is $O(1/(a\log P^+(a)))$. For $d\le x^{1/6}$, partial summation of \eqref{eq2.4} gives
\[
 \sum_{\substack{x^{1/3}\le a\le Cx\\ a\in\Pcal,\ d\mid a,\ P^+(a)\le y}}\frac1a
 \ll\frac{\log(2d)}d\exp(-c_1\log x/\log y).
\]
Consequently, with $L=\log x$,
\begin{align*}
 \|B_{x,d}\|_\infty+\Var B_{x,d}
 &\ll \sum_{\substack{x^{1/3}\le a\le Cx\\a\in\Pcal,\ d\mid a}}\frac1{a\log P^+(a)}\\
 &=\frac1L\int_0^\infty
 \sum_{\substack{x^{1/3}\le a\le Cx\\a\in\Pcal,\ d\mid a,\ P^+(a)<e^{L/t}}}\frac1a\dd t
 \ll\frac{\log(2d)}{dL}\int_0^\infty e^{-c_1t}\dd t.
\end{align*}
The inner sum vanishes when $e^{L/t}<2$. For $d>x^{1/6}$, the trivial harmonic bound gives $\|B_{x,d}\|_\infty+\Var B_{x,d}\ll L/d\ll\log^2(2d)/(dL)$.

For \eqref{eq3.17}, discard practical multiples with $P^+(n)\le Z$ by \eqref{eq2.4} and those with a repeated largest prime $p>Z$ by the bound $O(x/(dZ))$, since $d<Z$. Every remaining integer has a unique representation $n=ap$ with $a\in\Pcal$, $\max(Z,P^+(a))<p\le\theta(a)$ and $d\mid a$. For each $a$, put $J_a=(I/a)\cap(\max(Z,P^+(a)),\theta(a)]$. By the prime number theorem with its classical error term (see \cite{MV2007}), for nonempty $J_a$,
\[
 \sum_{p\in J_a}1=\int_{J_a}\frac{\dd v}{\log v}
  +O_N\bigl(x/(aL^{N+1})\bigr),
\]
since both endpoints are at least $Z$ and at most $Cx/a$. Substitution $u=av$ and summation over $a$ give \eqref{eq3.17}, the total error being $\ll_N (x/L^{N+1})\sum_{a\le Cx,d\mid a}a^{-1}\ll x/(dL^N)$.
\end{proof}

For $f(n)=\chi(2n)$, define its continuous Ramanujan coefficients by
\begin{equation}\label{eq:compressed}
 w_{x,q}(u)=\frac{2}{\varphi(q)}\sum_{d\mid q}d\mu(q/d)B_{2x,2d}(2u)\qquad(q\ge1).
\end{equation}
Throughout the model construction and its applications, take $\mathcal J_x=[x/2,4x]$. On this interval, \eqref{eq3.16} implies
\begin{equation}\label{eq:w-bv}
 \|w_{x,q}\|_\infty+\Var w_{x,q}\ll\frac{\tau(q)\log^2(4q)}{L\varphi(q)}.
\end{equation}
For every fixed $B,H>0$, $q\le L^B$ and intervals $J\subset\mathcal J_x$, expanding $R_q$ and using \eqref{eq3.17} yields
\begin{equation}\label{eq:compressed-moment}
 \frac1{\varphi(q)}\sum_{n\in J}f(n)R_q(n)
 =\int_J w_{x,q}(u)\dd u+O_{B,H}(xL^{-H}).
\end{equation}
Here and below $f(n)$ is considered at integer arguments only. The correlation integral to be recovered by the arithmetic transfer is
\begin{equation}\label{eq3.19}
 \mathcal M_x=\int_x^{2x}\sum_{q\ge1}\mu(q)w_{x,q}(u)w_{x,q}(u+1)\dd u.
\end{equation}
Its convergence follows from \eqref{eq:w-bv}.

\begin{proposition}[Evaluation of the model]\label{prop3.4}
Unconditionally,
\begin{equation}\label{eq3.20}
 \mathcal M_x=\Sser\int_{2x}^{4x}\frac{\dd t}{\log^2t}
 -2\mathfrak D_2\int_{2x}^{4x}\frac{\dd t}{\log^3t}+o(x/\log^3 x).
\end{equation}
\end{proposition}
\begin{proof}
Put $G_d(v)=c_d/\log v-M_d/\log^2 v$. For $d\le e^{L^{1/3}}$ and $u_0,t\in J=[u_0,u_1]\subset[cx,Cx]$, \eqref{eq3.17} gives
\begin{align*}
 \int_{u_0}^{t}(B_{x,d}-G_d)(v)\dd v
 &=P_d(t)-P_d(u_0)-c_d(\operatorname{Li}_1(t)-\operatorname{Li}_1(u_0))\\
 &\quad+M_d(\operatorname{Li}_2(t)-\operatorname{Li}_2(u_0))+O_N(x/(dL^N)).
\end{align*}
By Theorem~\ref{thm1.2}, \eqref{eq3.10} and Lemma~\ref{lem3.1}, this is $O(xH_d/L^2)$, with little-oh for fixed $d$. For $d>e^{L^{1/3}}$, \eqref{eq3.16} and Lemma~\ref{lem3.1} give
\[
 \int_J|B_{x,d}-G_d|(v)\dd v\ll\frac{x\log^2(2d)}{dL}\ll\frac{xH_d}{L^2}.
\]
Thus uniformly in $d\ge1$,
\begin{equation}\label{eq3.21}
 \sup_{t\in J}\left|\int_{u_0}^{t}(B_{x,d}-G_d)(v)\dd v\right|\ll xH_d/L^2,
\end{equation}
with little-oh for fixed $d$.
Define $g_q(u)=b_*(q)/\log(2u)-m_*(q)/\log^2(2u)$ and $K_q=\tau(q)\log^5(4q)/\varphi(q)$. Combining \eqref{eq3.21} with \eqref{eq:compressed} gives, on $[x,3x]$,
\[
 A_q:=\sup_{x\le t\le3x}\left|\int_x^t(w_{x,q}-g_q)(u)\dd u\right|
 \ll xK_q/L^2,
\]
with $A_q=o_q(x/L^2)$ for fixed $q$. Both $w_{x,q}$ and $g_q$ have supremum plus variation $O(K_q/L)$, by \eqref{eq:w-bv}, \eqref{eq:compressed-constants} and \eqref{eq3.3}. Abbreviate $w=w_{x,q}$ and $g=g_q$. The identity
\[
 w(u)w(u+1)-g(u)g(u+1)=(w-g)(u)w(u+1)+g(u)(w-g)(u+1)
\]
and Stieltjes integration by parts show that the integral of each term is $O(A_q K_q/L)$ (the shifted primitive is bounded by $2A_q$). Since $\sum_qK_q^2<\infty$, dominated convergence makes the sum of these errors $o(x/L^3)$. Moreover, $g_q'(u)\ll K_q/(xL^2)$, so
\[
 \sum_q\int_x^{2x}|g_q(u)(g_q(u+1)-g_q(u))|\dd u
 \ll L^{-3}\sum_q K_q^2.
\]
Expanding $g_q(u)^2$ now gives
\[
 \mathcal M_x=\sum_q\mu(q)b_*(q)^2\int_x^{2x}\frac{\dd u}{\log^2(2u)}
 -2\sum_q\mu(q)b_*(q)m_*(q)\int_x^{2x}\frac{\dd u}{\log^3(2u)}+o(x/L^3).
\]

It remains to relate the constants to \eqref{eq2.8}. For odd $r$, $c_{2r}=c_r$ and $M_{2r}=M_r$, since all practical integers greater than $1$ are even. Hence $b(2r)=b(r)$, $m(2r)=m(r)$, and $b_*(r)=2b(r)$, $m_*(r)=2m(r)$. For odd $r$, the divisor formulas also give $b_*(2r)=2b(4r)$ and $m_*(2r)=2m(4r)$. Using $R_r(2)=R_{2r}(2)=\mu(r)$, $R_{4r}(2)=-2\mu(r)$ for odd $r$, and $R_q(2)=0$ when $8\mid q$, we obtain
\begin{equation}\label{eq:compressed-identity}
 \Sser=\frac12\sum_q\mu(q)b_*(q)^2,\qquad
 \mathfrak D_2=\frac12\sum_q\mu(q)b_*(q)m_*(q).
\end{equation}
The substitution $t=2u$ proves \eqref{eq3.20}.
\end{proof}

\paragraph{Positivity.}
For $Q\in\mathbb N$ and $a\bmod Q$ put
\begin{align*}
 C_Q(a)&=Q\lim_{X\to\infty}\frac{\log X}{X}\sum_{\substack{n\le X\\n\equiv a\ (Q)}}\chi(n),\\
 W_Q(a)&=Q\lim_{X\to\infty}\frac{\log X}{X}\sum_{\substack{n\le X\\n\equiv a\ (Q)}}\chi(n)\log(\sigma(n)/n).
\end{align*}
The first limit and its unit invariance follow from \cite[Corollary~3]{W2021}. The second follows by the expansion in Lemma~\ref{lem3.1} and the same corollary modulo $[Q,p^j]$: a unit modulo $Q$ lifts to a unit modulo $[Q,p^j]$, preserving $p^j\mid n$. The summable majorant justifies the limit.
Since $C_d(C_Q)=c_d$ and $C_d(W_Q)=M_d$ for $d\mid Q$, formula~\eqref{eq2.7} gives
\begin{align*}
 S_Q&:=\operatorname{av}_Q C_Q(a)C_Q(a+2)=\sum_{q\mid Q}R_q(2)b(q)^2,\\
 D_Q&:=\operatorname{av}_Q W_Q(a)C_Q(a+2)=\sum_{q\mid Q}R_q(2)m(q)b(q).
\end{align*}
For $Q=k!$, absolute convergence gives $(S_Q,D_Q)\to(\Sser,\mathfrak D_2)$.

Take $12\mid Q$. Every practical number $n>2$ is even; if $v_2(n)=1$ then $3\mid n$ by \eqref{eq2.1}. Hence $C_Q(a)C_Q(a+2)>0$ implies that one class consists of multiples of $4$, the other of multiples of $6$. The divisor-sum ratios are at least $7/4$ and $2$, respectively. Thus
\[
 W_Q(a)C_Q(a+2)+C_Q(a)W_Q(a+2)\ge\log(7/2)C_Q(a)C_Q(a+2).
\]
Averaging, and using the evenness of both gcd-dependent functions, gives $2D_Q\ge\log(7/2)S_Q$.

To prove positivity, define $s_d=\operatorname{av}_Q(C_Q(a)\one_{(a,Q)=d})$, $\varpi_d=\mathbb P((u,Q)=d)$ and $\pi_{d,e}=\mathbb P((u,Q)=d,(u+2,Q)=e)$, for uniform $u\bmod Q$. Then
\[
 S_Q=\sum_{d,e\mid Q}s_ds_e\frac{\pi_{d,e}}{\varpi_d\varpi_e}.
\]
For $(d,e)=2$ and $s_ds_e>0$, one valuation at $2$ equals $1$ and the other is at least $2$: if both were $1$, the two practical classes would both require divisibility by $3$, contradicting $(d,e)=2$. The local ratio at $2$ is then $4$. For odd $p\mid Q$, write $i=v_p(d),\ j=v_p(e)$, with the valuations truncated at $v_p(Q)$. Since $\min(i,j)=0$, the local joint-to-marginal ratio is
\[
 \frac{\pi_{p;i,j}}{\varpi_{p;i}\varpi_{p;j}}=
 \begin{cases}
  1-(p-1)^{-2},&i=j=0,\\
  p/(p-1),&i+j>0.
 \end{cases}
\]
Here $\varpi_{p;i}$ is the marginal probability of truncated valuation $i$, and $\pi_{p;i,j}$ the joint probability at the two shifts. The CRT gives
\[
 \frac{\pi_{d,e}}{\varpi_d\varpi_e}\ge4\prod_{p>2}(1-(p-1)^{-2})>0.
\]
By \cite[Lemma~12 with $h=2$]{PW2022}, there are $\gg X^2/\log^2X$ pairs of practical integers $n_1,n_2\le X$ with $(n_1,n_2)=2$. Such pairs have $((n_1,Q),(n_2,Q))=2$. Passing to the fixed-$Q$ limits yields $\sum_{(d,e)=2}s_ds_e\gg1$, with an absolute positive lower bound independent of $Q$. Hence $S_Q\gg1$, and $Q=k!\to\infty$ proves
\[
 2\mathfrak D_2\ge\log(7/2)\Sser>0.
\]

\section{Arithmetic transference}\label{sec3.3}
\subsection{A determinant estimate}
Continue with $f(n)=\chi(2n)$ and put
\[
 R_z^*(n)=\one_{P^-(n)>z},\qquad L=\log x,
\]
where $z,Z$ have the values in \eqref{eq3.11}. We use $R_q$ exclusively for Ramanujan sums. All dyadic intervals and all parameters below refer to the original scale $x$.

We first isolate the analytic input. This is a weighted version of the determinant estimate of Lichtman \cite[Sections~6, 8--11]{Lichtman2026}. In particular, we will not invoke the special M\"obius correlation statement in his Proposition~7.1.

\begin{lemma}[Determinant transference]\label{lem:det}
Fix $\delta,C,A>0$. There is a fixed integer $k_0$ such that the following holds for any sufficiently large fixed $k\ge k_0$. Let $x/4\le MN\le3x$, $M,N\ge x^\delta$, and let $\alpha_m,\beta_n$ be supported on $(M,2M]$, $(N,2N]$, respectively, with absolute values at most $L^C$. Suppose $\alpha_m=0$ unless $P^-(m)>z$, and, for every fixed $B,H,C_0>0$,
\begin{equation}\label{eq:char-mellin}
 \sup_{\substack{q\le L^B,\ \xi\bmod q,\ |t|\le x^{C_0}\\ J\subset(M,2M]}}
 \left|\sum_{m\in J}\alpha_m\xi(m)m^{it}\right|\ll_{B,H,C_0}ML^{-H},
\end{equation}
where $J$ ranges over intervals and $\xi$ over Dirichlet characters.
Let $\mathcal P_i=(e^{\lambda_i},e^{2\lambda_i}]\cap\mathbb P$ $(1\le i\le k)$, where $L^{1/8}\le\lambda_1<\cdots<\lambda_k\le L^{1/4}$ and $\lambda_{i+1}\ge8\lambda_i$. Put $\mathcal A=\{p_1\cdots p_k:p_i\in\mathcal P_i\}$, and let $w(a)=\prod_i w_i(p_i)$, $|w_i|\le1$. Then, for $|W(c)|\le1$ and any interval $I\subset[x/2,3x]$,
\begin{equation}\label{eq:det}
 \sum_{\substack{m,n,a,c\\ mn\in I,\ mn+1=ac,\ a\in\mathcal A}}
 \alpha_m\beta_n w(a)W(c)\ll_A xL^{-A}.
\end{equation}
The bound is uniform in the intervals and weights subject to the stated hypotheses, including the constants in \eqref{eq:char-mellin}.
\end{lemma}
\begin{proof}
We adapt the proof of \cite[Propositions~7.1, 8.2 and 9.1]{Lichtman2026}. His parameters in (3.1) can be taken as $\alpha=1/8$, $\beta=3/10$, $\zeta=11/25$, $\varrho=1/2$ and $\jmath=1/16$; the separation ratio $8$ exceeds $19/3$. First remove $mn\in I$ as in his Proposition~7.1. Let $\mathcal S(\alpha,\beta)$ denote the sum in \eqref{eq:det} without the restriction $mn\in I$. Choose half-integers $u_1,u_2\asymp x$ with $mn\in I$ equivalent to $u_1<mn<u_2$. For $s=1/L+it$ put $\alpha_m^{(s)}=\alpha_m m^{-s}$, $\beta_n^{(s)}=\beta_n n^{-s}$. Truncated Perron inversion gives
\[
 \frac{1}{2\pi i}\int_{1/L-ix^3}^{1/L+ix^3}
 \frac{u_2^s-u_1^s}{s}\mathcal S(\alpha^{(s)},\beta^{(s)})\dd s
 +O(x^{-1}L^{O_k(1)})
\]
for the restricted sum. Here the error follows from the half-integer endpoints and $\sum_{v\asymp x}\tau(v)\tau(v+1)^k\ll xL^{O_k(1)}$ by Cauchy--Schwarz and divisor moments. The twists preserve \eqref{eq:char-mellin} by partial summation, and $\int_{-x^3}^{x^3}|1/L+it|^{-1}\dd t\ll L$. It therefore suffices to prove the unrestricted estimate with one extra power of $L$ saved.

Use the smooth dyadic partition $\eta_Y$ of \cite[(6.9)--(6.11)]{Lichtman2026} and set
\[
 S_Y(c)=\sum_{\substack{mn+1=ac\\a\in\mathcal A}}\eta_Y(a)w(a)\alpha_m\beta_n.
\]
Since $c\ll x/Y$ on the support, Cauchy--Schwarz and expansion of the square give
\begin{align*}
 \left|\sum_c W(c)S_Y(c)\right|^2&\ll\frac{x}{Y}\sum_c|S_Y(c)|^2,\\
 \sum_c|S_Y(c)|^2
 &=\sum_{\substack{a,b\in\mathcal A,\ m,n,r,s\\ bmn-ars=a-b,\ (a,b)=1}}
 \eta_Y(a)\eta_Y(b)w(a)\overline{w(b)}
 \alpha_m\overline{\alpha_r}\beta_n\overline{\beta_s}+O_H(xYL^{-H}).
\end{align*}
For coprime $a,b$, the determinant relation is equivalent to $(mn+1)/a=(rs+1)/b\in\mathbb N$. The common-prime error is bounded absolutely by his Lemma~6.2. Put $\mathcal V=\prod_i\sum_{p\in\mathcal P_i}p^{-1}\asymp_k1$ and $Q_{Y,w}=\mathcal V^{-2}\sum_c|S_Y(c)|^2$. With the kernels $H^{\rm maj},H^{\rm min}$ of \cite[(6.15)]{Lichtman2026}, define
\begin{align*}
 Q_{Y,w}^{\rm maj}&=\mathcal V^{-2}\sum_{a,b\in\mathcal A}\sum_{m,n,r,s}
 \eta_Y(a)\eta_Y(b)w(a)\overline{w(b)}\\
 &\qquad\times\alpha_m\overline{\alpha_r}\beta_n\overline{\beta_s}H^{\rm maj}(bmn-ars;a,b),\\
 Q_{Y,w}^{\rm min}&=Q_{Y,w}-Q_{Y,w}^{\rm maj}.
\end{align*}
These are the weighted analogues of (6.17)--(6.18) in that reference.

For the major arcs, (8.4)--(8.6) of \cite{Lichtman2026} reduce the bound to character--Mellin integrals involving the normalized polynomial $M^{-1}\sum_m\alpha_m\xi(m)m^{it}$. The separated weights merely change the coefficients of the normalized prime polynomials, still bounded by one. In the notation of (8.5), the integrals are bounded using
\[
 \int_{-T}^{T}|P(t)M_\xi(t)N_\Omega(t)|^2\dd t,\qquad T\ll xL^{O(1)},
\]
where $|P(t)|\ll1$ and $M_\xi,N_\Omega$ have normalized coefficients bounded by $L^C/M,L^C/N$, respectively. For $T\ll xL^B$, let $\mathcal E=\{t\in[-T,T]:|P(t)|>L^{-A_s}\}$ and let $\mathcal I$ be the unit intervals meeting $\mathcal E$. The product mean-square bound follows from the divisor second moment and the mean-value theorem for Dirichlet polynomials \cite{MV1974,MV2007}:
\[
 \int_{[-T,T]\setminus\mathcal E}|PM_\xi N_\Omega|^2\dd t
 \ll L^{-2A_s+4C+3}(1+T/(MN))
 \ll L^{-2A_s+4C+B+3}.
\]
The large-value estimate (8.6) and the separated-point estimate following it in \cite{Lichtman2026} give
\[
 \sum_{J\in\mathcal I}\sup_{t\in J}|N_\Omega(t)|^2\ll L^{2C+1}.
\]
These estimates use only the coefficient bounds. Replacing the M\"obius-specific Proposition~8.1 by \eqref{eq:char-mellin}, we obtain
\[
 \int_{\mathcal E}|PM_\xi N_\Omega|^2\dd t
 \ll L^{-2H'}\sum_{J\in\mathcal I}\sup_{t\in J}|N_\Omega(t)|^2
 \ll L^{-2H'+2C+1}.
\]
Both terms save any prescribed power of $L$ on choosing $A_s,H'$ sufficiently large, proving the required major arc bound.

For the minor arcs, first let $|w_i(p)|=1$ and extend $w$ multiplicatively to the squarefree active products. In the transition identity (9.8)--(9.12) of \cite{Lichtman2026}, the two endpoint states carry lists $bd$ and $ad$ with common auxiliary product $d$. Replacing the endpoint vector $F(\mathbf v,c)$ by $w(c)F(\mathbf v,c)$ inserts precisely
\[
 \overline{w(bd)}w(ad)=w(a)\overline{w(b)}.
\]
Roughness makes $c$ uniquely determined by the first coordinate of $\mathbf v$ on the nonzero support of $F$; the modified vector is therefore also a function of $\mathbf v$ alone. Its norm and supremum are unchanged.

For clarity, the weighted transition identity is obtained before applying the moment bound. Put $J_*=\lfloor L^\jmath\rfloor$ (the auxiliary list length), $d=\prod_{i=1}^k\prod_{l=1}^{J_*}p_{i,l}$, and
\[
 \mathcal U_{a,b,n,s}=\mathcal V^{-J_*}
 \sum_{\substack{p_{i,l}\in\mathcal P_i\ (1\le l\le J_*)\\
                 \mu^2(d)=1,\ (d,abns)=1}}\frac1d,
\]
where the auxiliary primes are ordered. Let $\sum^\dagger$ denote summation over $a,b\in\mathcal A$, $m,n,r,s$ on their supports with $(a,b)=1$ and $(b,s)=(a,n)=1$, and set
\[
 \mathcal C_w=\eta_Y(a)\eta_Y(b)w(a)\overline{w(b)}
              \alpha_m\overline{\alpha_r}\beta_n\overline{\beta_s}.
\]
Expanding the weighted pairings for the original operator $\mathsf T_D$ in \cite[(9.10)--(9.12)]{Lichtman2026} gives the exact identity
\[
 \sum_D\frac{\langle F_{w,D},\mathsf T_DF_{w,D}\rangle}{D}
 =\mathcal V^{-2}\sum^\dagger\mathcal C_w
 H^{\rm min}(bmn-ars;a,b)\mathcal U_{a,b,n,s}.
\]
Indeed the edge normalization (9.11) and the multiplicity $(J_*!)^k$ of the ordered auxiliary list are unchanged, and the two endpoint phases cancel on the common product $d$. By (9.14) of the same reference,
\[
 0\le1-\mathcal U_{a,b,n,s}
 \ll_k\bigl((J_*+1)^2+(J_*+1)L\bigr)e^{-L^{1/8}}.
\]
Since $|\mathcal C_w|\le|\mathcal C_1|$, the absolute bounds (9.2)--(9.3) show that replacing $\mathcal U_{a,b,n,s}$ by $1$ costs $O_{H,k}(xYL^{-H})$. Lemmas~6.2 and 9.2 justify the restrictions in $\sum^\dagger$ with the same error. Finally the good-state restriction in Lemma~9.4 is justified by the absolute one-edge estimates, which are unchanged by the phases. Writing $\mathsf A_D$ for the good-state operator, we obtain
\begin{equation}\label{eq:weighted-operator}
 Q_{Y,w}^{\rm min}=\sum_D\frac{\langle F_{w,D},\mathsf A_DF_{w,D}\rangle}{D}
 +O_{H,k}(xYL^{-H}).
\end{equation}
The transition kernel and its averaged moment $\mathcal T_R$ do not depend on the endpoint vector. In the notation of (9.20)--(9.24), the endpoint bound (9.21) gives
\[
 \|F_{w,D}\|_2\ll (DYMN)^{1/2}L^{2C},\qquad \|F_{w,D}\|_\infty\le L^{2C}.
\]
Consequently Lemma~9.5 and Proposition~9.6 of the same reference give, for $E_0$ chosen before $k$,
\begin{align*}
 \frac{|\langle F_{w,D},\mathsf A_DF_{w,D}\rangle|}{DYMN}
 &\ll L^{4C}(DY)^{1/(2R)}
       \left(\frac{\mathcal T_R}{DYMN}\right)^{1/(2R)}\\
 &\ll L^{4C-E_0},
\end{align*}
since $(DY)^{1/(2R)}=\exp(O_k(L^{\beta+\jmath-\varrho}))=O_k(1)$. Thus \eqref{eq:weighted-operator}, summing over $O_k(L)$ scales $D$, gives
\[
 |Q_{Y,w}^{\rm min}|\ll xYL^{4C-E_0+1}+O_H(xYL^{-H})\ll_H xYL^{-H}
\]
for $E_0>H+4C+2$. General weights $|w_i(p)|\le1$ follow by expressing them as means of independent unit phases and averaging the original linear sum.

Both arc estimates give $\sum_c|S_Y(c)|^2\ll_H xYL^{-H}$. Sum the Cauchy--Schwarz bound over the $O_k(L)$ dyadic scales with sufficiently large $H$.
\end{proof}

\subsection{Practical prefixes and centered rough factors}\label{sec3.4}
For $b\ge1$, put
\[
 \mathcal T(b)=\max_{p\mid b}\frac{p-1}{\sigma(b_{<p})},\qquad
 b_{<p}=\prod_{r<p}r^{v_r(b)},\qquad \mathcal T(1)=0.
\]
The criterion \eqref{eq2.1} implies the exact equivalence
\begin{equation}\label{eq:threshold}
 P^+(a)<P^-(b)\quad\Longrightarrow\quad
 ab\in\Pcal\ \Longleftrightarrow\ a\in\Pcal,\quad \mathcal T(b)\le\sigma(a).
\end{equation}
Indeed, under the strict ordering of the prime factors,
\begin{align*}
 ab\in\Pcal
 &\Longleftrightarrow a\in\Pcal,\quad p-1\le\sigma(ab_{<p})\quad(p\mid b)\\
 &\Longleftrightarrow a\in\Pcal,\quad
 \frac{p-1}{\sigma(b_{<p})}\le\sigma(a)\quad(p\mid b),
\end{align*}
which is precisely the threshold condition in \eqref{eq:threshold}.

Take $\delta_0=1/20$. For each $n\in\mathcal J_x\cap\mathbb N$ with $2n\in\Pcal$, choose the first complete initial prime-power product $2a$ exceeding $x^{\delta_0}$, and write $n=ab$. All prefix classes and models are constructed using the same base $x$ on $\mathcal J_x=[x/2,4x]$. The condition that $2a$ is the first such prefix is imposed on $a$, namely $2a>x^{\delta_0}$ and $2a/p^{v_p(2a)}\le x^{\delta_0}$ for $p=P^+(2a)$. Put $T=x^{\delta_0}$. Integers divisible by a prime power $p^j>T$, $j\ge2$, contribute at most
\[
 O\left(x\sum_{\substack{p^j>T\\j\ge2}}p^{-j}\right)
 \ll x\left(\sum_{p\le\sqrt T}T^{-1}+\sum_{p>\sqrt T}p^{-2}\right)
 \ll x^{1-\delta_0/2}.
\] The criterion and \eqref{eq2.2} now give
\begin{equation}\label{eq:prefix-sizes}
 x^{\delta_0}/2<a\ll x^{2\delta_0}L,\qquad b\asymp x/a.
\end{equation}
If $P^+(2a)\le z$, then $a_z(2n)>x^{\delta_0}$. Estimate~\eqref{eq:smooth-tail} shows that such integers contribute $O_H(xL^{-H})$ for every fixed $H$. We retain only prefixes with $P^+(2a)>z$, so the complementary factor $b$ is $z$-rough.

\begin{lemma}[Separation into prefix classes]\label{lem:prefix}
For every fixed $H>0$, there is a family of $L^{O_H(1)}$ pairs of nonnegative indicator functions $B_j(a),A_j(b)$, such that on $\mathcal J_x\cap\mathbb N$
\begin{equation}\label{eq:prefix-decomp}
 0\le \widetilde f(n):=\sum_j\sum_{ab=n}B_j(a)A_j(b)\le f(n),\qquad
 \sum_{n\in\mathcal J_x\cap\mathbb N}(f(n)-\widetilde f(n))\ll_H xL^{-H}.
\end{equation}
The $B_j$ are supported on prefixes satisfying \eqref{eq:prefix-sizes}, and $A_j(b)=\one_{P^-(b)>P_j}\one_{\mathcal T(b)\le S_j}$ for constants $P_j\ge z,S_j\gg x^{\delta_0}$.
\end{lemma}
\begin{proof}
Partition the retained prefixes by rounding $P^+(2a)$ upwards to $P_j$ and $\sigma(2a)$ downwards to $S_j$, using a geometric mesh of ratio $1+\rho$, $\rho=L^{-D}$. Both quantities are bounded by a fixed power of $x$; thus there are $L^{O(D)}$ classes. The indicator $B_j(a)$ includes practicality of $2a$, the first-prefix condition, and membership in its mesh class. With $A_j$ as stated, \eqref{eq:threshold} implies the lower approximation. There is no overcounting, since the strict ordering of the prime factors and the first-prefix condition determine $a$ uniquely.

Write $X=x/a$ for a fixed prefix. Rounding the least-prime-factor condition loses at most $O(X(\rho+z^{-1}))$ values of $b\asymp X$, by summing multiples of primes in the interval of relative width $\rho$ immediately above $P^+(2a)$. For the second condition a lost integer has some prime $r\mid b$ and $c=b_{<r}$ with
\[
 S_j\sigma(c)<r-1\le\sigma(2a)\sigma(c).
\]
For fixed $c$, sum multiples of $cr$ over this interval of primes, restricting to $cr\ll X$. Its reciprocal prime sum is $O(\rho+1/(S_j\sigma(c)))$. The resulting count is bounded by
\[
 X\sum_{c\ll X}\frac{\rho+1/(S_j\sigma(c))}{c}\ll X(\rho L+L/x^{\delta_0}).
\]
Summing these errors over the retained prefixes gives
\[
 \sum_{a\ll x}\frac{x}{a}\bigl(\rho L+L/x^{\delta_0}+z^{-1}\bigr)
 \ll xL^2(\rho+x^{-\delta_0}+z^{-1})\ll_H xL^{-H}
\]
for $D>H+2$; the exceptional sets were already bounded. This proves \eqref{eq:prefix-decomp}.
\end{proof}

For each class we construct a single density for all real $t>0$. Its restriction to a dyadic interval $[U,2U]$ in the range of $b$ is used in the estimates below. Define
\begin{equation}\label{eq:rough-density}
 \rho_j(t)=\sum_{\substack{P^-(c)>P_j,\ \mathcal T(c)\le S_j\\
 \max(Z,P_j,P^+(c))<t/c\le S_j\sigma(c)+1}}
 \frac{1}{c\log(t/c)},
 \qquad D_j(t)=\rho_j(t)/V(z),
\end{equation}
and set $\alpha_j(b)=A_j(b)-R_z^*(b)D_j(b)$. Only $c\le 2U/Z$ can occur on $[U,2U]$; each summand has supremum plus variation $O(1/(c\log Z))$. Hence by Mertens' theorem,
\begin{equation}\label{eq:rough-bv}
 \|D_j\|_{\infty,[U,2U]}+\Var_{[U,2U]}D_j
 \ll\frac{1}{V(z)\log Z}\sum_{c\le2U/Z}\frac1c
 \ll L^{21/25}\ll L.
\end{equation}
The bound is independent of the mesh. Summing the bounds over a bounded number of dyadic intervals gives the same $O(L)$ bound on $\mathcal J_x/a$ for every retained prefix $a$.

\begin{lemma}[Character--Mellin centering]\label{lem:rough-center}
For every fixed $B,H,C_0>0$, uniformly in the mesh classes, $U$ as in \eqref{eq:prefix-sizes}, and $J\subset[U,2U]$,
\begin{equation}\label{eq:rough-center}
 \sup_{\substack{q\le L^B,\ \xi\bmod q,\ |t|\le x^{C_0}}}
 \left|\sum_{b\in J}\alpha_j(b)\xi(b)b^{it}\right|\ll_{B,H,C_0}UL^{-H}.
\end{equation}
\end{lemma}
\begin{proof}
Both terms of $\alpha_j$ are supported on $z$-rough integers. The contribution of $b$ with $P^+(b)\le Z$ is $O_H(UL^{-H})$ by \eqref{eq:smooth-tail}; repeated largest primes above $Z$ cost $O(U/Z)$. Otherwise $b=cp$, where $p$ is the unique largest prime. The condition defining $A_j$ is precisely the interval restriction on $p$ in \eqref{eq:rough-density}, together with the conditions on $c$ there. This follows by separating the last term in $\mathcal T(cp)$.

By Walsh \cite[Lemma~5.1]{Walsh2026}, which uses the zero-free half-plane in \cite{QRH2026}, for $P\ge Z/2$, $P\ll x$, $I\subset[P,2P]$, $q\le L^B$ and $|t|\le x^{C_0}$,
\begin{equation}\label{eq:twisted-prime-new}
 \sum_{p\in I}\xi(p)p^{it}=\one_{\xi=\xi_0}\int_I\frac{v^{it}}{\log v}\dd v+O_{B,H,C_0}(PL^{-H}).
\end{equation}
Indeed, smooth the interval ends on a scale $PL^{-D_1}$, at a cost $O(PL^{-D_1}+1)$ in both the sum and integral. The smoothed weight in $v/P$ has derivatives of polynomial logarithmic size and support in $[1/2,3]$. Walsh's estimate gives an additional error $O(P^{15/16}L^{O(1)})$, which is $O_H(PL^{-H})$ because $\log P\gg L^{3/5}$. Choose $D_1>H+1$.

Sum \eqref{eq:twisted-prime-new} for each $c$, splitting the prime ranges dyadically and increasing $H$ to absorb the harmonic and dyadic losses. We obtain
\begin{equation}\label{eq:rough-actual}
 \sum_{b\in J}A_j(b)\xi(b)b^{it}=\one_{\xi=\xi_0}\int_J\rho_j(v)v^{it}\dd v+O_H(UL^{-H}).
\end{equation}
The principal-character integral is exact as written because $c$ and the primes in the sum are coprime to $q$. For $|t|\le L^{B_1}$, apply Lemma~\ref{lem2.1} to $b=r+qv$ in each reduced class. For primes dividing $q$ roughness is automatic and at every other prime $p\le z$ one class of $v\bmod p$ is excluded. The density is
\[
 \frac1q\prod_{\substack{p\le z\\p\nmid q}}(1-1/p)=\frac{V(z)}{\varphi(q)}.
\]
Stieltjes summation gives
\begin{align*}
 \sum_{b\in J}R_z^*(b)D_j(b)\xi(b)b^{it}
 &=\frac{V(z)}{\varphi(q)}\sum_{r\bmod q}^{*}\xi(r)\int_JD_j(v)v^{it}\dd v
       +O_H(UL^{-H})\\
 &=\one_{\xi=\xi_0}\int_J\rho_j(v)v^{it}\dd v+O_H(UL^{-H}).
\end{align*}
Here $U\gg x^{1-2\delta_0}/L$, so the additive sieve error $x^{o(1)}$ is negligible, and the variation losses are polynomial in $L$. Subtracting \eqref{eq:rough-actual} proves \eqref{eq:rough-center} in this range.

For higher frequencies the integral in \eqref{eq:rough-actual} is $O(UL^C/|t|)$ by \eqref{eq:rough-bv}. To bound the model, write
\begin{equation}\label{eq:sieve-expansion-new}
 R_z^*(b)=\sum_{\substack{e\mid b,\ P^+(e)\le z\\\omega(e)\le K}}\mu(e)+\mathcal E(b),\qquad
 |\mathcal E(b)|\le\sum_{\substack{e\mid b,\ P^+(e)\le z\\\omega(e)=K+1}}\mu^2(e),
\end{equation}
where $K=\lceil C_1\log_2 x\rceil$ and $\omega(e)$ counts distinct prime factors. All divisors in the expansion and error are $\le z^{K+1}=x^{o(1)}$. The absolute sum of the error on $[U,2U]$ is bounded by
\[
 \ll U\frac{(\sum_{p\le z}p^{-1})^{K+1}}{(K+1)!}+x^{o(1)}\ll_H UL^{-H}
\]
when $C_1$ is sufficiently large. In each remaining sum put $b=ev$, split into residue classes modulo $q$, and use partial summation against $D_j(ev)$. With $W=U/e\ge x^{1-2\delta_0-o(1)}$, the exponential sum of $v^{it}$ on any one class modulo $q$ is bounded uniformly on subintervals as follows. For $|t|\le W^{1/4}$, Euler summation and the integral of $v^{it}$ give $O(W/(q|t|)+1+|t|)$. For $W^{1/4}<|t|\le x^{C_0}$, put $N_0=W/q$ and write $v=q\ell+r$. The phase $\phi(\ell)=(t/2\pi)\log(q\ell+r)$ satisfies
\[
 |\phi^{(j)}(\ell)|\asymp_j |t|N_0^{-j}\ll x^{-c_2}
\]
for some $c_2>0$ on choosing a fixed $j$ sufficiently large compared with $C_0/(1-2\delta_0)$. For subintervals of length $H_0\ge N_0x^{-c_1}$,
\[
 H_0^j|\phi^{(j)}(\ell)|\gg_j |t|x^{-jc_1}\gg x^{c_3}
\]
with fixed $c_1,c_3>0$ sufficiently small. The higher derivative test \cite[Chapter~2]{GK1991} thus gives $O(N_0x^{-c_0})$ for some $c_0>0$ on these subintervals, and the trivial estimate suffices on shorter ones. Thus, after the polynomial variation and modulus losses, the model sum is $O_H(UL^{-H})$ for $L^{B_1}<|t|\le x^{C_0}$, choosing $B_1$ large. Indeed the sum over $e$ of $1/e$ is at most $1/V(z)\ll L$, and the number of $e$ is $x^{o(1)}$. This proves the lemma.
\end{proof}

\subsection{Transfer at the fixed shift}\label{sec3.5}
We next show that the first endpoint can be centered without losing information about the second endpoint. The following separation argument is included to justify the use of the determinant estimate for a nonmultiplicative indicator.

\begin{lemma}\label{lem:practical-det}
Under the hypotheses of Lemma~\ref{lem:det} on $\alpha,\beta$, one has, for every fixed $A>0$,
\[
 \sum_{mn\in I}\alpha_m\beta_n f(mn+1)\ll_A xL^{-A}.
\]
\end{lemma}
\begin{proof}
Choose $k$ as in Lemma~\ref{lem:det}, initially with a saving greater than $A+2$. Take $k$ disjoint broad prime windows $(\exp(L^{a_i}),\exp(L^{b_i})]$ with fixed $1/8<a_1<b_1<\cdots<a_k<b_k<1/4$. They may be chosen with positive gaps. Partition the interior of each into full intervals $(e^\lambda,e^{2\lambda}]$ with $\lambda=2^j L^{1/8}$; the union of full intervals in each window contains another window of fixed exponents strictly between its endpoints. For a practical integer $2v\asymp x$, absence of a prime divisor in a window $(e^{L^a},e^{L^b}]$ forces its $e^{L^a}$-smooth initial component to have size $\gg e^{L^b}/L$, by \eqref{eq2.1} and \eqref{eq2.2}. Writing $y_0=e^{L^a}$, $y_1=e^{L^b}$, estimate~\eqref{eq:smooth-tail} with $T=c_0 y_1/L$ for a sufficiently small absolute $c_0>0$ bounds the number of exceptions by
\[
 \ll x\log y_0\exp\left(-\frac{\log(c_0y_1/L)}{\log y_0}\right)
 \ll xL^a e^{-c L^{b-a}}\ll_H xL^{-H}.
\]
Thus all but a negligible set of the practical $2v$ hit one full interval in each broad window. Prime squares from these windows cost $O(xe^{-L^{1/8}})$. If $\mathcal E$ is the union of these exceptions, its contribution with the original coefficients is at most
\[
 L^{2C}\sum_{v\in\mathcal E}\tau(v-1)
 \ll L^{2C}|\mathcal E|^{1/2}\left(\sum_{v\ll x}\tau(v-1)^2\right)^{1/2}
 \ll_H xL^{-H},
\]
on increasing the initial saving.

In each broad window take the first full interval containing a divisor of $v$, then the least prime divisor $p_i$ in that interval. There are $O_k((\log_2 x)^k)$ choices of the active intervals, and the broad gaps ensure their separation ratio is at least $8$ for large $x$. Write $v=pc$ with $p=p_1\cdots p_k$. Partition the prime powers of $2c$ into blocks $C_0,\ldots,C_k$ by the lower endpoints of the active intervals: $C_0$ consists of the prime powers below the first interval, $C_i$ those from the lower endpoint of interval $i$ to the lower endpoint of interval $i+1$ (or to infinity if $i=k$). Endpoints are assigned according to the open-left, closed-right convention for the active intervals. The passive requirements of no prime in earlier full intervals of each window depend only on $c$. Requiring $p_i<P^-(C_i)$ puts the chosen prime before the remaining block. On these supports the criterion \eqref{eq2.1}, and then \eqref{eq:threshold} for each block, become
\begin{align*}
 C_0\in\Pcal,\qquad
 p_i-1&\le\sigma(C_0\cdots C_{i-1})\prod_{l<i}(p_l+1),\\
 \mathcal T(C_i)&\le\sigma(C_0\cdots C_{i-1})\prod_{l\le i}(p_l+1)\qquad(1\le i\le k).
\end{align*}
The threshold and ordering conditions for an empty block are automatic; the condition on $p_i-1$ is still imposed. Conditions on the $C_i$ and the passive intervals may be included in a bounded function of $c$. The strict order inequalities, together with these inequalities, ensure uniqueness of the chosen $p_i$ off the prime-square exceptions. Thus the restricted practical indicator has an exact sum over these representations.

Split the residual weights into the at most $2^k$ patterns of empty blocks, which depend only on $c$. Write the remaining comparisons as $\boldsymbol{1}_{\Phi_i\ge0}$, $\boldsymbol{1}_{\Psi_i\ge0}$ and $\boldsymbol{1}_{\Theta_i>0}$, where, with the last two expressions used only for $C_i>1$,
\begin{align*}
 \Phi_i&=\log\sigma(C_0\cdots C_{i-1})+\sum_{l<i}\log(p_l+1)-\log(p_i-1),\\
 \Psi_i&=\log\sigma(C_0\cdots C_{i-1})+\sum_{l\le i}\log(p_l+1)-\log\mathcal T(C_i),\\
 \Theta_i&=\log P^-(C_i)-\log p_i.
\end{align*}
The comparison $\Phi_i\ge0$ is imposed also when $C_i=1$; the other two conditions are then automatic. Each argument has the form $t=H_0(c)+\sum_i H_i(p_i)$ with $|t|\ll_k L$. Smooth the step over a width $\rho=L^{-D_2}$ and extend it periodically with period $T\asymp_k L$, placing its other transition outside this range. For the resulting smooth function $H_\rho$, integration by parts gives, for $j\ne0$,
\[
 |\widehat H_\rho(j)|\ll \min\{ |j|^{-1},T/(\rho j^2)\},\qquad
 \sum_{j\in\mathbb Z}|\widehat H_\rho(j)|\ll 1+\log(2T/\rho)\ll_{D_2,k}\log_2 x.
\]
Its Fourier expansion separates since
\[
 e(jt/T)=e(jH_0(c)/T)\prod_i e(jH_i(p_i)/T).
\]
Thus the total Fourier mass of the $O(k)$ comparisons is $(\log_2 x)^{O(k)}$.

We verify that smoothing causes negligible error in the original arithmetic sum. In each nonconstant comparison, hold $c$ and all but one selected prime fixed; there is a selected prime on which the logarithmic argument depends through $\pm\log p_i$, $\pm\log(p_i-1)$ or $\pm\log(p_i+1)$. Its derivative with respect to $\log p_i$ is bounded away from zero. The transition set therefore restricts that prime to relative width $O(L^{-D_2})$. After dyadic subdivision of the prime ranges, the number of choices is $O(L^{-D_2}P+1)$ on a prime interval of scale $P\ge\exp(L^{1/8})$. Summing over the other prime factors and the residual integer $c$ shows that the number of boundary representations is $O_k(xL^{O(k)}(L^{-D_2}+e^{-L^{1/8}}))$. For example, in each dyadic box there are $O(x/\prod_i P_i)$ choices of $c$ and at most $O(P_i)$ choices for each unrestricted prime; there are $O(L^k)$ boxes. Let $r(v)$ count these boundary representations. Then $r(v)\ll L^k$ and the preceding count bounds $\sum_v r(v)$. Including the original coefficients, the error is at most
\begin{align*}
 L^{2C}\sum_v r(v)\tau(v-1)
 &\le L^{2C}\Big(\sum_v r(v)^2\Big)^{1/2}\Big(\sum_{v\ll x}\tau(v-1)^2\Big)^{1/2}\\
 &\ll_k xL^{O(k+C)}(L^{-D_2}+e^{-L^{1/8}})^{1/2}\ll_A xL^{-A}.
\end{align*}
Here $D_2$ is chosen after $k$, with enough extra saving for the active interval choices. Prime-square exceptions, even with the representation multiplicity $O(L^k)$, are negligible by the same argument.

The resulting separated sums are exactly of the form \eqref{eq:det}. Their total Fourier mass and the number of choices of intervals are $(\log_2 x)^{O(k)}=L^{o(1)}$, with $k$ fixed. Lemma~\ref{lem:det} therefore supplies the requested saving. This order of choices avoids any loss proportional to a power of $L$ with exponent growing with the number of selected primes.
\end{proof}

Define
\[
 G_x(n)=\sum_j\sum_{ab=n}B_j(a)R_z^*(b)D_j(b).
\]
By Lemma~\ref{lem:prefix}, $\widetilde f-G_x=\sum_j(B_j*\alpha_j)$ and
\begin{align*}
 \sum_{x<n\le2x}(f(n)-G_x(n))f(n+1)
 &=\sum_j\sum_{x<ab\le2x}B_j(a)\alpha_j(b)f(ab+1)+O_H(xL^{-H})\\
 &\ll_A xL^{-A}.
\end{align*}
For the last bound apply Lemmas~\ref{lem:rough-center} and~\ref{lem:practical-det} on dyadic boxes with, for example, $\delta=\delta_0/2$, taking the savings large enough for all classes and boxes. In particular,
\begin{equation}\label{eq:one-side-new}
 \sum_{x<n\le2x}f(n)f(n+1)=\sum_{x<n\le2x}G_x(n)f(n+1)+O_A(xL^{-A}).
\end{equation}
The mesh is chosen first; the determinant saving is then chosen to absorb the number of classes and dyadic boxes. Lemma~\ref{lem:rough-center} is uniform in the classes. The complete order of parameter choices is recorded below after \eqref{eq:fixed-transfer-final}.

Apply \eqref{eq:sieve-expansion-new} to $G_x$ and set
\[
 \mathcal E_K=\{e:\mu^2(e)=1,\ P^+(e)\le z,\ \omega(e)\le K\},\qquad
 g_m(u)=\sum_{\substack{ae=m\\e\in\mathcal E_K}}\mu(e)\sum_j B_j(a)D_j(u/a).
\]
Since $a\ll x^{2\delta_0}L$ and $e\le z^{K+1}=x^{o(1)}$, the resulting model is
\begin{equation}\label{eq:divisor-model-new}
 H_x(n)=\sum_{\substack{m\mid n\\m\le x^{1/5}}}g_m(n),\qquad
 \|g_m\|_{\infty,\mathcal J_x}+\Var_{\mathcal J_x}g_m\ll L\tau(m).
\end{equation}
The variation bound follows from \eqref{eq:rough-bv} and the fact that each prefix lies in at most one class. By the absolute remainder bound in \eqref{eq:sieve-expansion-new},
\begin{align*}
 \sum_{n\in\mathcal J_x\cap\mathbb N}|G_x(n)-H_x(n)|
 &\le \sum_{a,j}B_j(a)\sum_{b\asymp x/a}|D_j(b)\mathcal E(b)|\\
 &\ll_H L\sum_{a\ll x^{2\delta_0}L}\frac{x}{aL^H}\ll_H xL^{2-H}.
\end{align*}
Choose the sieve depth for an arbitrarily large saving. All these model bounds hold on $\mathcal J_x$, and the variation exponent is independent of the mesh and sieve depth. This construction does not assert that the original indicator is approximable in absolute mean by a short divisor sum. It is the centered correlation \eqref{eq:one-side-new} that allows its replacement.

\section{Ramanujan dispersion and proof of the main theorem}\label{sec3.6}
We establish the distribution estimate needed for the second endpoint. Its more general form is useful for the applications in Section~\ref{sec:applications}.

\begin{lemma}[Distribution in a fixed reduced class]\label{lem:dispersion}
Let $h$ be a fixed nonzero integer, $0<\vartheta<17/33$, and $A,C>0$. Then
\begin{equation}\label{eq:dispersion-new}
 \sum_{\substack{m\le x^\vartheta\\(m,h)=1}}\tau(m)^C
 \sup_{J\subset[x,3x]}
 \left|\sum_{\substack{n\in J\\n\equiv h\ (m)}}f(n)-\frac{1}{\varphi(m)}\sum_{\substack{n\in J\\(n,m)=1}}f(n)\right|\ll_{A,C,h,\vartheta} xL^{-A},
\end{equation}
where $J$ ranges over intervals.
\end{lemma}
\begin{proof}
We apply \cite[Corollary~1.1(i)]{FR2022}, not a maximum-over-classes Bombieri--Vinogradov theorem. To verify its convolution hypothesis, take $y_0=e^{L^{1/8}},y_1=e^{L^{1/4}}$. Off $O_H(xL^{-H})$ exceptional integers, each practical $2n$ has a first prime $p>y_0$ in $(y_0,y_1]$, appearing once. Indeed the absence of this window forces the $y_0$-smooth prefix to exceed $y_1/O(L)$, so \eqref{eq:smooth-tail} applies as in Lemma~\ref{lem:practical-det}; prime squares cost $O(x/y_0)$. Write $2n=ApB$, where $A$ is the $y_0$-smooth prefix and $P^-(B)>p$. Then $A$ is even and practical; the remaining conditions are $p\le\sigma(A)+1$ and $(p+1)\sigma(A)\ge\mathcal T(B)$, by \eqref{eq:threshold}. For fixed $v=AB/2$, $A,B$ are determined and these conditions restrict $p$ to an interval. On each dyadic prime scale $P$, subdivide into intervals of relative width $L^{-D}$, retaining only those lying entirely in the permitted interval for $v$. This represents the retained indicator as a sum of $L^{O(D)}$ standard convolutions of two bounded coefficients, the short one an indicator of primes in a fixed interval. There is at most one permitted representation of each integer. The total loss in count is $O(xL^{O(1)}(L^{-D}+y_0^{-1}))$ since at most two boundary intervals per scale are omitted for each $v\asymp x/P$.

For $(a,q)=1$, $I\subset(P,2P]$, and an auxiliary integer $r$, the classical Siegel--Walfisz theorem \cite{MV2007} (and the trivial estimate for $q>(\log P)^{A+2}$) gives
\begin{align*}
 &\sum_{\substack{p\in I\\p\equiv a\ (q),\ (p,r)=1}}1
 -\frac1{\varphi(q)}\sum_{\substack{p\in I\\(p,qr)=1}}1\\
 &\hspace{2cm}=O_A\big(P(\log P)^{-A}+\omega(r)\big)
 =O_A\big(\tau(r)P(\log P)^{-A}\big).
\end{align*}
The $\omega(r)$ term accounts for the removed primes dividing $r$. Thus the short coefficient satisfies the Siegel--Walfisz condition in \cite{FR2022}. The length parameter $P$ is between $e^{L^{1/8}}/2$ and $2e^{L^{1/4}}$. For $Q\le x^\vartheta$ and sufficiently small fixed $\epsilon>0$ it satisfies
\[
 e^{L^\epsilon}\le P\le Q^{-11/12}x^{17/36-\epsilon},
\]
since $17/36-11\vartheta/12>0$. Thus Corollary~1.1(i) applies to every dyadic block of moduli and every convolution. The product restriction is a dyadic interval as in that corollary. For each mesh endpoint $t\in[x,3x]$, a cumulative sum up to $t$ is a sum over $(t/2,t],(t/4,t/2],\ldots$; the factors in a contributing box have product comparable to $x$, so only a bounded number of these intervals contribute. The estimates of the corollary remain valid at these comparable scales. Take differences of cumulative sums on a grid of spacing $\Delta\ll xL^{-D'}$ to treat grid endpoints; sum over the polynomial logarithmic number of grid endpoints before taking the per-modulus supremum. For each modulus separately, moving an arbitrary endpoint to the grid changes the discrepancy by $O(\Delta/\varphi(m)+1)$, since $0\le f\le1$. Summation over $m\le x^\vartheta$ costs $O(\Delta L+x^\vartheta)$, uniformly in the chosen endpoints. The discarded exceptional integers are controlled by $\sum_n(f-\widetilde f)(n)\tau(|n-h|)$ and the coprimality main term; Cauchy--Schwarz and the divisor second moment give arbitrary logarithmic saving. Choosing all mesh savings large gives the unweighted assertion with the interval supremum.

Finally, if $E_m$ denotes the nonnegative interval supremum, the trivial bound $E_m\ll x/\varphi(m)$ and Cauchy--Schwarz give (summing only over $(m,h)=1$)
\begin{align*}
 \left(\sum_{m\le x^\vartheta}\tau(m)^C E_m\right)^2
 &\le \left(\sum_{m\le x^\vartheta} E_m\right)
        \left(\sum_{m\le x^\vartheta}\tau(m)^{2C}E_m\right)\\
 &\ll_H x^2 L^{-H}\sum_{m\le x^\vartheta}\frac{\tau(m)^{2C}}{\varphi(m)}
 \ll_C x^2 L^{-H+O_C(1)}.
\end{align*}
The last bound follows from the standard Euler product estimate for divisor moments. Taking $H$ large proves the weighted result.
\end{proof}

We record the finite Ramanujan expansion in the form needed here. Let $H_x$ be as in \eqref{eq:divisor-model-new}, and set
\begin{equation}\label{eq:ramanujan-new}
 r_{x,q}(u)=\sum_{\substack{m\le x^{1/5}\\q\mid m}}\frac{g_m(u)}{m}.
\end{equation}
Then the divisor identity $\one_{m\mid n}=m^{-1}\sum_{q\mid m}R_q(n)$ implies
\[
 H_x(n)=\sum_{q\le x^{1/5}}r_{x,q}(n)R_q(n).
\]
By \eqref{eq:divisor-model-new},
\begin{align*}
 \|r_{x,q}\|_\infty+\Var r_{x,q}
 &\ll L\sum_{v\le x^{1/5}/q}\frac{\tau(qv)}{qv}
 \le\frac{L\tau(q)}q\sum_{v\le x^{1/5}/q}\frac{\tau(v)}v
 \ll L^3\frac{\tau(q)}q.
\end{align*}
More importantly, for $m\ge1$,
\begin{equation}\label{eq:unit-ramanujan}
 \frac{\one_{(n,m)=1}}{\varphi(m)}=\frac1m\sum_{q\mid m}\frac{\mu(q)}{\varphi(q)}R_q(n).
\end{equation}
Both identities follow from the divisor formula for Ramanujan sums and multiplicativity. The latter identity is the mechanism by which the distribution estimate gives a Ramanujan correlation, rather than just a bound for individual arithmetic progressions.

Apply Lemma~\ref{lem:dispersion} with $h=1$, using Stieltjes summation against $g_m(n)$ in \eqref{eq:divisor-model-new}, and then \eqref{eq:unit-ramanujan}. We obtain
\begin{align}
 \sum_{x<n\le2x}H_x(n)f(n+1)
 &=\sum_{m\le x^{1/5}}\frac1{\varphi(m)}\sum_{\substack{x<n\le2x\\(n+1,m)=1}}g_m(n)f(n+1)+O_A(xL^{-A})\notag\\
 &=\sum_{q\le x^{1/5}}\frac{\mu(q)}{\varphi(q)}
 \sum_{x<n\le2x}r_{x,q}(n)R_q(n+1)f(n+1)+O_A(xL^{-A}).\label{eq:second-transfer}
\end{align}
Using $\sum_{x<n\le2x}|R_q(n+1)|\ll x\tau(q)$ for $q\le x^{1/5}$, the part with $q>Q=L^B$ is $\ll xL^3\sum_{q>Q}\tau(q)^2/(q\varphi(q))$. The series tail is $O_\epsilon(Q^{-1+\epsilon})$. We can therefore restrict \eqref{eq:second-transfer} to $q\le Q$ with arbitrary logarithmic saving. The exponent in the variation bound for $r_{x,q}$ is independent of the mesh and the sieve depth, so $B$ may be fixed in terms of the final target saving before their accuracies are chosen.

\paragraph{Identification of the Ramanujan coefficients.}
For $q\le Q=L^B<z$, the centered factor is supported on $(b,q)=1$, so $R_q(ab)=R_q(a)$. Hence
\begin{align*}
 \frac1{\varphi(q)}\sum_{n\in J}(\widetilde f(n)-G_x(n))R_q(n)
 &=\sum_{a,j}\frac{B_j(a)R_q(a)}{\varphi(q)}\sum_{b\in J/a}\alpha_j(b)\\
 &\ll_H\sum_a\frac{x}{aL^H}\ll_H xL^{1-H},
\end{align*}
by Lemma~\ref{lem:rough-center} at the principal character of modulus one and $t=0$ (subdividing the $b$-range dyadically). Since $|R_q|/\varphi(q)\le1$, the absolute errors in \eqref{eq:prefix-decomp} and \eqref{eq:divisor-model-new} have the same logarithmic saving. Increasing the initial savings, we obtain, uniformly in intervals $J\subset[x,3x]$,
\[
 \frac1{\varphi(q)}\sum_{n\in J}(f(n)-H_x(n))R_q(n)\ll_H xL^{-H}.
\]
For $J=(s,t]$, expansion over $n=m\ell$ gives
\[
 \frac1{\varphi(q)}\sum_{n\in J}\one_{m\mid n}R_q(n)
 =\frac1{\varphi(q)}\sum_{s/m<\ell\le t/m}R_q(m\ell)
 =\frac{t-s}{m}\one_{q\mid m}+O(q),
\]
because $R_q(m\ell)$ has period dividing $q$ and mean $\varphi(q)\one_{q\mid m}$. Stieltjes summation now yields
\begin{align*}
 \frac1{\varphi(q)}\sum_{n\in J}H_x(n)R_q(n)
 &=\int_J r_{x,q}(u)\dd u+O\left(q\sum_{m\le x^{1/5}}(\|g_m\|_\infty+\Var g_m)\right)\\
 &=\int_J r_{x,q}(u)\dd u+O(x^{1/5}L^{O_B(1)}).
\end{align*}
Comparing with \eqref{eq:compressed-moment}, we have
\begin{equation}\label{eq:model-agreement}
 \sup_{J\subset[x,3x]}\left|\int_J(r_{x,q}(u)-w_{x,q}(u))\dd u\right|\ll_H xL^{-H}\quad(q\le Q).
\end{equation}

Truncate \eqref{eq:second-transfer} at $Q$. By \eqref{eq:compressed-moment}, partial summation against $r_{x,q}$, followed by \eqref{eq:model-agreement} and \eqref{eq:w-bv}, gives
\begin{align*}
 &\sum_{x<n\le2x}H_x(n)f(n+1)\\
 &=\sum_{q\le Q}\frac{\mu(q)}{\varphi(q)}\sum_{x<n\le2x}r_{x,q}(n)R_q(n+1)f(n+1)+O_A(xL^{-A})\\
 &=\int_x^{2x}\sum_{q\le Q}\mu(q)r_{x,q}(u)w_{x,q}(u+1)\dd u+O_A(xL^{-A})\\
 &=\int_x^{2x}\sum_{q\le Q}\mu(q)w_{x,q}(u)w_{x,q}(u+1)\dd u+O_A(xL^{-A}).
\end{align*}
The variation bounds are polynomial in $L$ independently of the mesh and sieve accuracies; the latter and the centering and determinant savings can therefore be chosen after $B$ to absorb all these losses. By \eqref{eq:w-bv},
\[
 \int_x^{2x}\sum_{q>Q}|w_{x,q}(u)w_{x,q}(u+1)|\dd u
 \ll\frac{x}{L^2}\sum_{q>Q}\frac{\tau(q)^2\log^4(4q)}{\varphi(q)^2}
 \ll_\epsilon\frac{x}{L^2}Q^{-1+\epsilon}.
\]
Taking $B$ sufficiently large and combining with \eqref{eq:one-side-new} and the absolute error for $H_x$ proves
\begin{equation}\label{eq:fixed-transfer-final}
 \sum_{x<n\le2x}f(n)f(n+1)=\int_x^{2x}\sum_{q\ge1}\mu(q)w_{x,q}(u)w_{x,q}(u+1)\dd u+O_A(xL^{-A}).
\end{equation}
Thus the fixed-shift sum equals $\mathcal M_x$ of \eqref{eq3.19}, up to an error with arbitrary logarithmic saving.

\paragraph{Order of parameter choices.}
Fix the final saving $A>0$ and the power-scale exponents in Section~\ref{sec3.3}. Both Ramanujan tails above are $O(xL^3Q^{-1/2})$, with an absolute exponent independent of the mesh. Choose $B>2(A+4)$ and $Q=L^B$ first. For the coefficient comparison and Stieltjes summation choose a working saving $H>A+B+10$; the bounds for $g_m$, $r_{x,q}$ and $w_{x,q}$ used there have exponents independent of all subsequent accuracies.

Next take the prefix mesh exponent $D$ in Lemma~\ref{lem:prefix} large enough for saving $H$, and choose the coefficient of $\log_2 x$ in the sieve depth of \eqref{eq:divisor-model-new} to give the same saving after summation over prefixes. There are $O(L^{2D+2})$ prefix classes and $O(L^2)$ dyadic boxes, so take the saving in Lemma~\ref{lem:practical-det} larger than $H+2D+5$. The rough-factor coefficient satisfies $|\alpha_j|\ll L$ independently of $D$, hence one may use a fixed coefficient exponent, say $C=2$. In Lemma~\ref{lem:det} first specify the required saving for the quadratic form (including the dyadic and Perron losses), then choose $E_0$ larger than that saving plus $4C+2$, followed by $A_0$ and a sufficiently large fixed $k$ as in \cite[Proposition~9.6]{Lichtman2026}. The relations
\[
 \beta+\jmath=29/80<\varrho=1/2<1-\beta-\jmath=51/80
\]
ensure that the auxiliary moment parameters are admissible. After fixing $k$, choose the smoothing exponent $D_2$ in Lemma~\ref{lem:practical-det}; the total Fourier mass is only $(\log_2 x)^{O(k)}=L^{o(1)}$, so increasing $D_2$ does not require changing $k$. Finally use Lemma~\ref{lem:rough-center} with the character and frequency bounds and the saving demanded by the major arcs (and take the corresponding internal sieve and smoothing accuracies there). These estimates are available for every fixed such choice, uniformly in the prefix classes. All exponents and accuracy constants are fixed before $x$ tends to infinity; the corresponding cutoffs, auxiliary list lengths and moment orders then vary with $x$ as specified.

\begin{proof}[Proof of Theorem~\ref{thm1.1}]
Put $M(x)=\Sser\operatorname{Li}_2(x)-2\mathfrak D_2\operatorname{Li}_3(x)$. Since $T_2(4x)-T_2(2x)=\sum_{x<n\le2x}f(n)f(n+1)$ for $x\ge2$, Proposition~\ref{prop3.4} and \eqref{eq:fixed-transfer-final} give, with $\varepsilon(y)\to0$,
\[
 T_2(2y)-T_2(y)=M(2y)-M(y)+\varepsilon(y)y/\log^3 y.
\]
Sum over $y=x/2^j\ge\sqrt x$. The omitted initial interval has length $O(\sqrt x)$, and
\[
 \sum_{\substack{j\ge1\\x/2^j\ge\sqrt x}}
 \frac{|\varepsilon(x/2^j)|\,x/2^j}{\log^3(x/2^j)}
 \ll\frac{x}{\log^3x}\sup_{y\ge\sqrt x}|\varepsilon(y)|
 =o(x/\log^3x).
\]
This proves \eqref{eq1.2}. Finally,
\[
 \operatorname{Li}_2(x)=\frac{x}{\log^2x}+\frac{2x}{\log^3x}+O(x/\log^4x),
 \qquad
 \operatorname{Li}_3(x)=\frac{x}{\log^3x}+O(x/\log^4x),
\]
which gives the stated equivalent form.
\end{proof}

\section{Further Applications}\label{sec:applications}
The proof separates a fixed-shift correlation into two different tasks. The determinant estimate transfers a centered rough factor without requiring multiplicativity; the dispersion estimate and finite Ramanujan expansion recover the local correlations of the resulting divisor model. We give an example of the latter mechanism and describe the structural hypothesis under which the former can be reused.

\subsection{Mixed correlations with divisor sums}
The argument leading to \eqref{eq:second-transfer} is not particular to the model $H_x$. Let $0<\vartheta<17/33$, and suppose
\[
 G(n)=\sum_{m\mid n,\ m\le x^\vartheta}\lambda_m,
 \qquad |\lambda_m|\ll \tau(m)^C,
 \qquad \widehat G(q)=\sum_{\substack{m\le x^\vartheta\\q\mid m}}\frac{\lambda_m}{m}.
\]
By Lemma~\ref{lem:dispersion} with $h=-1$ and \eqref{eq:unit-ramanujan}, for every fixed $A>0$,
\begin{equation}\label{eq:mixed-application}
 \sum_{x<n\le2x}f(n)G(n+1)
 =\sum_{q\le x^\vartheta}\mu(q)\widehat G(q)
 \frac{1}{\varphi(q)}\sum_{x<n\le2x}f(n)R_q(n)+O_A(xL^{-A}).
\end{equation}
For example, the identity applies to divisor weights whose support extends beyond the square-root range. Using \eqref{eq2.3} and the divisor expression for $R_q$ gives
\[
 \frac{1}{\varphi(q)}\left|\sum_{x<n\le2x}f(n)R_q(n)\right|
 \ll\frac{x\tau(q)\log(4q)}{L\varphi(q)},
 \qquad |\widehat G(q)|\ll\frac{\tau(q)^C}{q}L^{O_C(1)}.
\]
Consequently the series in \eqref{eq:mixed-application} can be truncated at $q\le L^B$, with arbitrarily large logarithmic saving if $B$ is sufficiently large. Thus large divisor moduli need not produce a large spectral range.

\begin{corollary}\label{cor:squarefree}
Let $Q_{\rm sf}(X)=\sum_{n\le X}\chi(2n)\mu^2(n+1)$, and let $b_*(q),m_*(q)$ be as in \eqref{eq:compressed-constants}.
Then, as $X\to\infty$,
\begin{gather*}
 Q_{\rm sf}(X)=\frac{C_{\rm sf}}2\operatorname{Li}_1(2X)
 -\frac{M_{\rm sf}}2\operatorname{Li}_2(2X)+o(X/\log^2 X),\\
 C_{\rm sf}=\frac1{\zeta(2)}\sum_{q\ge1}\frac{\mu^2(q)b_*(q)}{\prod_{p\mid q}(p^2-1)},\
 M_{\rm sf}=\frac1{\zeta(2)}\sum_{q\ge1}\frac{\mu^2(q)m_*(q)}{\prod_{p\mid q}(p^2-1)}.
\end{gather*}
Both series converge absolutely and $C_{\rm sf}>0$.
\end{corollary}
\begin{proof}
Put $D=x^{1/10}$. The identity $\mu^2(n+1)=\sum_{d^2\mid n+1}\mu(d)$ gives
\begin{align*}
 \sum_{x<n\le2x}\left|\mu^2(n+1)-\sum_{\substack{d^2\mid n+1\\d\le D}}\mu(d)\right|
 &\le\sum_{D<d\le\sqrt{2x+1}}\left(\frac{x}{d^2}+1\right)\\
 &\ll x^{9/10}+x^{1/2}.
\end{align*}
Since $d^2\le x^{1/5}$ in the truncated sum, Lemma~\ref{lem:dispersion} with $h=-1$ applies. Moreover,
\[
 x\sum_{d>D}\frac1{\varphi(d^2)}
 \ll x\sum_{d>D}\frac{\log(2d)}{d^2}
 \ll x^{9/10}L\ll_A xL^{-A}.
\]
Thus, by inclusion--exclusion,
\begin{align*}
 Q_{\rm sf}(2x)-Q_{\rm sf}(x)
 &=\sum_{d\ge1}\frac{\mu(d)}{\varphi(d^2)}
 \sum_{\substack{x<n\le2x\\(n,d)=1}}f(n)+O_A(xL^{-A})\\
 &=\sum_{d\ge1}\frac{\mu(d)}{\varphi(d^2)}\sum_{e\mid d}\mu(e)
 \bigl(P_{2e}(4x)-P_{2e}(2x)\bigr)+O_A(xL^{-A}).
\end{align*}
For fixed $e$, Theorem~\ref{thm1.2} gives
\begin{align*}
 P_{2e}(4x)-P_{2e}(2x)
 &=c_{2e}\bigl(\operatorname{Li}_1(4x)-\operatorname{Li}_1(2x)\bigr)\\
 &\quad-M_{2e}\bigl(\operatorname{Li}_2(4x)-\operatorname{Li}_2(2x)\bigr)
 +o_e(x/L^2).
\end{align*}
By \eqref{eq3.10} and Lemma~\ref{lem3.1}, the error divided by $x/L^2$ is $O(H_{2e})$ uniformly in $e$. Since $H_{2e}=\log^5(4e)/(2e)\ll1$,
\[
 \sum_{d\ge1}\frac1{\varphi(d^2)}\sum_{e\mid d}H_{2e}
 \ll\sum_{d\ge1}\frac{\tau(d)\log(2d)}{d^2}<\infty.
\]
Dominated convergence therefore gives the second-order expansion on $(x,2x]$ with coefficients
\[
 C'=\sum_{d\ge1}\frac{\mu(d)}{\varphi(d^2)}\sum_{e\mid d}\mu(e)c_{2e},\qquad
 M'=\sum_{d\ge1}\frac{\mu(d)}{\varphi(d^2)}\sum_{e\mid d}\mu(e)M_{2e}.
\]
Using \eqref{eq:unit-ramanujan} and \eqref{eq:compressed-constants}, we have
\begin{align*}
 C'&=\frac12\sum_{d\ge1}\frac{\mu(d)}{d^2}\sum_{q\mid d^2}\mu(q)b_*(q)\\
 &=\frac12\sum_{q\ge1}\mu(q)b_*(q)\sum_{\substack{d\ge1\\q\mid d^2}}\frac{\mu(d)}{d^2}.
\end{align*}
The rearrangement is justified by \eqref{eq:compressed-constants} and \eqref{eq3.3}, which give $|b_*(q)|+|m_*(q)|\ll_\epsilon q^{-1+\epsilon}$; for squarefree $d$ the sum over squarefree $q\mid d^2$ has at most $\tau(d)$ terms, and $\sum_d\tau(d)/d^2<\infty$. For squarefree $q$,
\[
 \sum_{\substack{d\ge1\\q\mid d^2}}\frac{\mu(d)}{d^2}
 =\frac{\mu(q)}{q^2}\prod_{p\nmid q}(1-p^{-2})
 =\frac{\mu(q)}{\zeta(2)}\prod_{p\mid q}\frac1{p^2-1}.
\]
Thus $C'=C_{\rm sf}/2$; replacing $b_*(q)$ by $m_*(q)$ gives $M'=M_{\rm sf}/2$. Both Ramanujan series converge absolutely by the same bound. Dyadic summation yields the global formula.

For positivity, let $\kappa=\prod_p(1-1/(p(p-1)))>0$. The coprimality main term above satisfies
\begin{align*}
 \sum_{x<n\le2x}f(n)\sum_{\substack{d\ge1\\(n,d)=1}}\frac{\mu(d)}{\varphi(d^2)}
 &=\sum_{x<n\le2x}f(n)\prod_{p\nmid n}\left(1-\frac1{p(p-1)}\right)\\
 &\ge\kappa\bigl(P_2(4x)-P_2(2x)\bigr).
\end{align*}
The left-hand side is $(C_{\rm sf}+o(1))x/L$, and the right-hand side is $(2\kappa c_2+o(1))x/L$. Hence $C_{\rm sf}\ge2\kappa c_2>0$.
\end{proof}

\subsection{Other recursively defined sets}
The structural identities underlying Lemmas~\ref{lem:prefix} and~\ref{lem:practical-det} are not specific to the divisor sum $\sigma$. For example, let $F$ be a positive multiplicative function and consider integers satisfying
\[
 p_i\le F(p_1^{v_1}\cdots p_{i-1}^{v_{i-1}})+1\qquad(1\le i\le k).
\]
For a factorization into ordered prime blocks $ab$ with $P^+(a)<P^-(b)$, membership reduces to membership of $a$ and the single comparison
\[
 F(a)\ge\max_{p\mid b}\frac{p-1}{F(b_{<p})}.
\]
For $t\ge2$, let $\mathcal D_t$ be the set of integers with $t$-dense divisors. Its criterion is $p_i\le t\,p_1^{v_1}\cdots p_{i-1}^{v_{i-1}}$ (see \cite{Saias1997,W2015}). Under the same ordering of prime factors,
\begin{align*}
 ab\in\mathcal D_t
 &\iff a\in\mathcal D_t,\quad p\le t a b_{<p}\quad(p\mid b)\\
 &\iff a\in\mathcal D_t,\quad a\ge\max_{p\mid b}\frac{p}{t b_{<p}},
\end{align*}
where a maximum over the empty set is understood to be zero. These identities explain why the decomposition into a prefix and a rough factor, together with a separate small-prime extraction at the shifted endpoint, is a useful starting point beyond practical numbers. For an extension of the full asymptotic formula, one must still verify the power-scale prefix bounds, the exceptional-set bounds, the weighted centering estimate \eqref{eq:char-mellin}, the relevant one-variable local density expansion, and a distribution estimate in the reduced residue classes needed for the finite divisor model, such as Lemma~\ref{lem:dispersion}. Neither the determinant estimate alone nor the formal Ramanujan expansion supplies these arithmetic inputs. In particular, no higher-order shifted correlation or general asymptotic for all recursively defined sets is asserted here.

\section*{Acknowledgements}
OpenAI ChatGPT and Codex were used to assist with the organization of the manuscript, refinement of the English exposition, literature searches, exploration of proof strategies, verification of notation and cross-references, and numerical computations. The author takes full responsibility for the mathematical arguments, references, and final version of the manuscript.
\section*{Conflict of interest}
The author declares that there are no competing interests.
\bibliographystyle{plain}
\bibliography{twin_ramanujan_final}
\end{document}